\documentclass[11pt,reqno]{amsart}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=5.76in,textheight=8.5in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174B62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Twin connectivity and grain-boundary compatibility under measurement uncertainty},pdfauthor={123456}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lam}{\mathrm{lam}}
\newcommand{\pc}{\mathrm{pc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\BTO}{\ensuremath{\mathrm{BaTiO}_3}}
\newcommand{\FePd}{\ensuremath{\mathrm{Fe}_{70}\mathrm{Pd}_{30}}}

\numberwithin{equation}{section}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.5\linespacing\@plus.7\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother
\title[Twin connectivity and uncertain grain boundaries]{Twin connectivity and grain-boundary compatibility under measurement uncertainty}
\author{123456}
\date{December 2026}
\begin{document}
\begin{abstract}
This paper separates its mathematical proofs from a standalone guide for external experimentalists. On the mathematical track (Sections~\ref{sec:p3orth}--\ref{sec:uncertainty}), we classify low-leaf binary laminates for six-well cubic-to-orthorhombic transformations with distinct stretches. Every face-diagonal variant pair admits two twin systems (\(K_6\), \(30\) branches)---even when the pure-metric affine hull drops from dimension five to three---whereas the cube-diagonal twin graph is \(K_{3,3}\) (\(18\) branches, affine dimension two). Two- and three-leaf metric images have dimensions one and two in both families, while face-diagonal wells admit three-distinct-variant three-leaf trees and raise the four-leaf metric dimension from two to three if and only if stretches lie on six disjoint algebraic surfaces, all excluded across the specified Cu--Al--Ni lattice box and at both evaluated Ti--Ni--Cu diffraction cells. At fixed distinct stretches, \(\mathcal C_{r,s}\) (\(1\le r,s\le4\)) contains an open set precisely when \(\min(r,s)\ge2\) and \(\max(r,s)\ge3\), or \(\{r,s\}=\{1,4\}\) on those six face-diagonal strata; along straight principal-stretch rays with fixed distinct rates, \(\liminf_{\eps\to0}\mathbb P(\mathcal C_{2,4})>0\) universally whereas \(\mathbb P(\mathcal C_{2,3})\) and \(\mathbb P(\mathcal C_{3,3})\) vanish away from each family's resonance hyperplane (middle rate equal to the other two's mean in the cube family; \(2A=B+C_*\) in the face family) and have positive lower limits at resonance. A variant-count-independent polyconvex defect bound yields uniform metric mismatch floors, constitutive layer-energy bounds, and Brouwer existence certificates across error balls.

On the experimental and dynamical track (Sections~\ref{sec:experiments}--\ref{sec:dynamics}, distilled without variational formalism in Section~\ref{sec:takeaways}), a \(19{,}200\)-test four-material sweep certifies one-way boundaries at \((0.25^\circ,1^\circ)\) relative-rotation and normal radii in \BTO\ (\(8/24\) sampled facets) and \FePd\ (\(4/24\)) and two-way matches in \(273\text{ K}\) Ti--Ni--Cu (\(18/24\)), whereas at \((2^\circ,3^\circ)\) zero of \(24\) four-leaf existence tests close. In O'Reilly et al.'s \BTO\ traces, coherent bulk monodomain matching in their Fig.~4(d) is excluded against \(K^{\pc}\) within the tested \((3^\circ,10^\circ)\) near-vertical envelope (though G3's out-of-plane third variant and steep tilts match the two segments with different local G4 twin fractions), a virtual vertical-plane three-grain model of their Fig.~6 pore with shared two-variant states has worst-face Frobenius floor \(>0.001978\) at \(t=4.03/3.99\), and we identify a \(20.502^\circ\) versus \(40^\circ\) table-to-text angle discrepancy in Miyazaki et al.'s Cu--Al--Ni specimen S2. In ten finite-time 3D phase-field runs at fixed \(52.1691^\circ\) disorientation and nearly equal single-variant cost, both one-way and two-way controls develop and retain all three resolved variants in each grain, separating stress-free mismatch floors from finite-time domain counts.
\end{abstract}
\maketitle
% --- BEGIN INLINED sections/introduction.tex ---
\section{Interface compatibility, measurement uncertainty, and two-track roadmap}\label{sec:intro}

Two adjacent parent crystals undergoing the same structural phase transformation need not fit together coherently along their shared grain boundary. Apart from special degenerate cases such as zero cubic disorientation (where identical single variants match across every plane), coherent stress-free matching depends jointly on the relative crystallographic rotation between the two parent grains and on the unit normal of the interface plane dividing them. In experimental practice, those two geometric inputs are rarely known to equal precision: electron backscatter diffraction (EBSD) or transmission Kikuchi diffraction (TKD) resolves crystal orientations to a fraction of a degree, whereas a two-dimensional micrograph records only the surface trace of a boundary while leaving its subsurface inclination through the specimen thickness unmeasured. Evaluating compatibility at one assumed boundary plane and certifying what holds uniformly across a neighborhood of orientation, inclination, and lattice-parameter errors therefore pose distinct mathematical problems.

This paper is organized along two tracks so that mathematical analysts and non-mathematical materials researchers can access their respective results without friction:
\begin{itemize}
\item \textbf{Mathematical track (Sections~\ref{sec:p3orth}--\ref{sec:uncertainty}).} Section~\ref{sec:p3orth} establishes the exact finite-strain and straight-ray small-strain geometry of low-leaf binary laminates for both six-well cubic-to-orthorhombic transformation families, determining their twin graphs, pure-metric affine hulls, three- and four-leaf semialgebraic metric dimensions, exceptional algebraic strata, and resonant small-strain limits. Section~\ref{sec:uncertainty} proves a variant-count-independent polyconvex covariance-defect bound, uniform tangential metric mismatch floors, specified equal-layer elastic energy bounds, and Brouwer fixed-point existence certificates over joint orientation, boundary-normal, and shared-lattice error balls.
\item \textbf{Experimental, dynamical, and standalone applied track (Sections~\ref{sec:experiments}--\ref{sec:takeaways}).} Section~\ref{sec:experiments} applies error-ball certification retrospectively to published scanning transmission electron microscopy (STEM) and room-temperature pseudocubic TKD domain traces in barium titanate (\BTO) \cite{oreilly}, crystallographic orientations of copper--aluminium--nickel (Cu--Al--Ni) bicrystals \cite{miyazaki} paired with diffraction lattice boxes measured on separate specimens \cite{otsuka}, and constructed angle-matched Cu--Al--Ni and B19 titanium--nickel--copper (Ti--Ni--Cu) boundary controls \cite{nam,pushin,kimura}. Section~\ref{sec:dynamics} compares zero-wall-energy kinematic directionality against finite-time three-dimensional Allen--Cahn and spectral-elasticity evolution on a constructed bicrystal pair sharing the exact same relative crystal rotation (\(52.1691^\circ\) disorientation) and nearly identical single-variant elastic cost. \emph{Readers seeking operational experimental conclusions without variational or interval-arithmetic formalism may jump directly from this introduction to Section~\ref{sec:takeaways}}, which is written as a standalone guide.
\end{itemize}

\subsection{Kinematic formulation and quantifier structure on the mathematical track}
In a single parent crystal frame, each martensitic variant \(i\) is defined by a positive definite symmetric stretch matrix \(U_i\in\R^{3\times3}\), and the stress-free energy wells form \(K=\bigcup_i\SO U_i\), all sharing a common positive determinant. A first-order laminate is a convex average of two deformation gradients whose difference has rank at most one (permitting rank zero when two child gradients coincide); iterating this operation along a finite binary tree produces a macroscopic laminate gradient. Throughout this paper, leaves of a binary laminate tree are counted with multiplicity independently of whether terminal variant labels or gradients coincide, and trees with fewer than \(r\) leaves are included in the \(r\)-leaf class (representing any smaller tree by splitting leaves at zero rank-one jump). We denote by \(E_r^{\lam}\) the macroscopic gradients of binary rank-one trees with at most \(r\) leaves, setting \(E_1=K\) and \(E_2=E_2^{\lam}\). Keeping leaf multiplicity distinct from variant cardinality is essential already at \(r=3\): the right metrics \(\mathcal M_2=\{F^\top F:F\in E_2\}\) of \(E_2\) form one-dimensional simple-twin arcs, whereas re-entering an earlier well along a moving second twin normal generates two-dimensional two-variant metric sheets inside \(\mathcal M_3\) (from \(E_3^{\lam}\)) without activating a third variant. Excluding \(E_2\) therefore rules out single-interface stripe twins rather than every two-variant arrangement. At the opposite extreme, the polyconvex hull \(K^{\pc}\) relaxes all finite laminates; excluding a state against \(K^{\pc}\) excludes arbitrarily fine trees inside it.

Passing to the right Cauchy--Green metric \(C=F^\top F\) removes the left rigid rotation on a deformed grain. Let \(G\in\SO\) map laboratory coordinates into a grain's parent crystal frame, let \(n\in S^2\) be a unit laboratory boundary normal, and let \(T\in\R^{3\times2}\) collect two orthonormal columns spanning \(n^\perp\). The induced tangential metric in laboratory coordinates is the \(2\times2\) Gram matrix
\[
 T^\top G^\top C G T.
\]
For positive-determinant gradients \(F_A,F_B\), equality of their \(2\times2\) tangential Gram matrices is equivalent to Hadamard jump compatibility across \(n^\perp\) up to a global proper rotation: the resulting linear isometry between the deformed tangent frames \((F_A G_A)T\) and \((F_B G_B)T\) extends uniquely via their cross products to \(Q\in\SO\) satisfying \((Q F_B G_B-F_A G_A)T=0\), so the gradient jump vanishes on \(n^\perp\) and has rank at most one. This condition constrains all three independent entries of the \(2\times2\) face metric rather than a single scalar strain projection along a visible trace.

In the crystal frame of grain \(A\), the interface is parameterized by its reference normal \(m=G_A n\in S^2\) (up to sign) and relative crystal rotation \(R=G_B G_A^\top\in\SO\) (fixing \(G_A\) as gauge; a common right rotation of \(G_A\) and \(G_B\) at fixed laboratory \(n\) changes \(m\) and alters compatibility). Over an uncertainty set \(\mathcal U\) in \((m,R)\) and a box of lattice parameters shared by both grains, quantifier order governs every conclusion:
\begin{itemize}
\item A \emph{uniform exclusion certificate} establishes a strictly positive tangential metric mismatch floor for \emph{every} input in \(\mathcal U\) and \emph{every} state in the specified laminate or hull classes (yielding a physical energy-density floor once a constitutive layer model and modulus are specified).
\item A \emph{uniform compatibility certificate} proves via Brouwer's fixed-point theorem that for \emph{every} input \(g\in\mathcal U\) there \emph{exists} at least one admissible laminate tuple \(x(g)\) with zero tangential mismatch, without asserting uniqueness or continuous root selection across \(\mathcal U\).
\item A \emph{mixed ball} exhibits two certified inputs in \(\mathcal U\) with opposite outcomes (or an exact mirror center paired with analytically proved incompatible perturbations in every open neighborhood), whereas an \emph{unresolved} label records only that the present sufficient exclusion, existence, and witness tests do not decide the entire set \(\mathcal U\).
\end{itemize}

\subsection{Scope of the experimental audits and relation to prior work}
Ball and James formulated coherent martensitic mixtures and habit planes via rank-one connections \cite{bj}. Hane and Shield classified compound, type~I, and type~II orthorhombic twins and special multi-variant microstructures \cite{hane,generalhane} (our branch counts identify an ordered variant pair with its reversal), and Ball and Galanopoulou studied support-size thresholds across polycrystal boundaries \cite{bg}. Companion Paper~1 classified three-well tetragonal four-leaf metric sheets and one-way \((E_2,E_4^{\lam})\) boundaries \cite{paperone}, and Companion Paper~2 analyzed triple-junction Frank closure, grain-size crossovers, and million-voxel polycrystal elasticity \cite{papertwo}.

Here we extend exact low-leaf metric-dimension and small-strain theorems to six-well orthorhombic crystals, build rigorous error-ball certifiers, and audit published datasets alongside matched dynamical controls. In Section~\ref{sec:uncertainty}, transformation stretches for \BTO\ \cite{fu}, \FePd\ \cite{cui}, Cu--Al--Ni \cite{otsuka}, and \(273\text{ K}\) Ti--Ni--Cu \cite{kimura} are transferred computationally onto \(24\) randomly sampled and \(6\) purposively selected three-dimensional facets of one measured \texttt{Small IN100} parent network \cite{mtex}. In Section~\ref{sec:experiments}, retrospective comparisons distinguish room-temperature \BTO\ trace audits \cite{oreilly} (keeping correlated traces on one bent boundary or around one pore grouped rather than counting them as independent statistical trials), Cu--Al--Ni bicrystal reconstructions \cite{miyazaki,otsuka}, and constructed twist/tilt controls. Throughout, kinematic certificates test coherent stress-free reference interfaces; thin-foil surface relaxation, electrostatics, diffuse wall energy, plasticity, and fracture enter separately when interpreting real specimens and finite-time simulations.
% --- END INLINED sections/introduction.tex ---
% --- BEGIN INLINED sections/theory.tex ---
\section{Six-well orthorhombic laminates, exceptional strata, and small-strain resonance}
\label{sec:p3orth}

We begin on the mathematical track by determining how passing from three tetragonal variants to six orthorhombic variants changes twin connectivity, the dimensions of three- and four-leaf metric sets, and the measure of compatible grain boundaries. Write \(C=F^\top F\) for the right Cauchy--Green metric of a deformation gradient \(F\). Throughout this section, all six orthorhombic energy wells have equal positive determinant and share three pairwise distinct positive principal stretches \(\alpha,\beta,\gamma>0\). Let \(\mathcal M_j=\{F^\top F:F\in E_j^{\lam}\}\) denote the semialgebraic set of metrics realized by binary rank-one laminates with at most \(j\) leaves (counted with multiplicity and including lower-leaf trees, with \(\mathcal M_4\) covering both balanced \((2+2)\) and unbalanced \((1+(1+2))\) tree topologies; because multiple twin branches meet at pure wells, we write \(\dim\mathcal M_j\) for its semialgebraic dimension and reserve ``sheet'' or ``manifold'' for smooth regular pieces). In the crystal frame of the first grain, a planar interface is specified by its unit normal \(m\in S^2\) and relative crystal rotation \(R\in\SO\). We write \(\mathcal C_{r,s}\subset S^2\times\SO\) for the set of pairs \((m,R)\) where some \(C\in\mathcal M_r\) and \(R^\top D R\) (\(D\in\mathcal M_s\)) agree as bilinear forms on \(m^\perp\), equipping \(S^2\times\SO\) with the product probability measure \(\mathbb P\) of normalized surface area on \(S^2\) and normalized Haar measure on \(\SO\).

\subsection{Cube-diagonal versus face-diagonal twin graphs and affine metric hulls}
Cubic-to-orthorhombic transformations divide into two crystallographic families. The \emph{cube-diagonal} family consists of the six coordinate permutations of \(\operatorname{diag}(\alpha^2,\beta^2,\gamma^2)\). For the \emph{face-diagonal} family (including \(\gamma_1'\) Cu--Al--Ni and B19 Ti--Ni--Cu), two orthorhombic axes bisect a pair of cubic axes while the singleton axis lies along the remaining cubic axis. Setting
\[
 a=\alpha^2,\qquad b=\frac{\beta^2+\gamma^2}{2},\qquad
 c=\frac{\beta^2-\gamma^2}{2},\qquad d=a-b,\qquad H=bd+c^2,
\]
the six face-diagonal well metrics \(A_i^\sigma\), indexed by singleton cubic axis \(i\in\{1,2,3\}\) and shear sign \(\sigma\in\{-1,+1\}\), read
\[
 A_i^\sigma=bI+d\,e_i e_i^\top+\sigma c\,(e_j e_k^\top+e_k e_j^\top),\qquad \{i,j,k\}=\{1,2,3\}.
\]
Pairwise distinctness of \((\alpha,\beta,\gamma)\) is equivalent to \(b>|c|>0\) and \(a\ne b\pm c\) (\(d\ne\pm c\)), while permitting \(d=0\) (\(a=b\)). Define the exceptional face-diagonal algebraic locus by
\begin{equation}
 dH(d^2-4c^2)(H^2-4a^2c^2)=0.
 \label{eq:p3orth-exception}
\end{equation}

Our first theorem shows that the two six-well families have sharply different twin graphs, and that all \(15\) face-diagonal variant pairs remain twin-connected (\(K_6\)) even at \(d=0\), where the affine hull of the six pure metrics (a finite zero-dimensional set itself) drops in dimension from five to three.

\begin{theorem}[Twin graphs and pure-metric affine hulls]\label{thm:p3orth-twins}
For every triple of pairwise distinct positive stretches \((\alpha,\beta,\gamma)\):
\begin{enumerate}
\item The cube-diagonal twin graph is \(K_{3,3}\), carrying two twin systems on each of its nine edges (\(18\) signed twin branches). The face-diagonal twin graph is \(K_6\), carrying two twin systems on each of its fifteen edges (\(30\) signed twin branches).
\item The affine hull of the six pure well metrics has dimension two in the cube-diagonal family, whereas in the face-diagonal family it has dimension five when \(d\ne0\) and dimension three when \(d=0\). Restricted to \(m^\perp\) for a generic unit normal \(m\in S^2\), the affine hull of the projected pure metrics has dimension two in the cube-diagonal family and dimension three in the face-diagonal family (including \(d=0\)).
\end{enumerate}
\end{theorem}
\begin{proof}
Two distinct equal-determinant positive definite metrics are joined by a rank-one gradient jump across a plane if and only if their difference vanishes as a bilinear form on that plane: aligning the deformed images of a plane basis by a proper rotation produces gradients differing solely along the plane normal. Because equal-determinant distinct positive definite matrices have an indefinite difference, a singular difference has rank two with signature \((+,-,0)\), so its quadratic form factors into two distinct real linear forms defining the two unoriented twin normals.

In the cube-diagonal family, the difference of two diagonal permutations is singular precisely when they differ by a transposition, partitioning the six permutations by parity into \(K_{3,3}\). In the face-diagonal family, same-axis pairs \((i^+,i^-)\) have difference \(\pm2c(e_j e_k^\top+e_k e_j^\top)\) with twin normals \(e_j,e_k\). For distinct singleton axes \(i\ne j\) and signs \(\sigma,\tau\in\{\pm1\}\), evaluating \(A_i^\sigma-A_j^\tau\) on \(x=(x_1,x_2,x_3)^\top\) gives
\[
 x^\top(A_i^\sigma-A_j^\tau)x=(x_i-\sigma\tau x_j)\bigl[d(x_i+\sigma\tau x_j)-2\tau c\,x_k\bigr],
\]
whose two linear factors remain independent when \(d=0\) since \(c\ne0\), yielding \(K_6\).

Differences among the six cube-diagonal metrics span the two-dimensional traceless diagonal subspace. Differences among the six face-diagonal metrics span the three independent off-diagonal shears (via \(A_i^+-A_i^-\)) and, when \(d\ne0\), the two-dimensional traceless diagonal subspace as well (via \(\tfrac12(A_i^++A_i^-)-\tfrac12(A_j^++A_j^-)=d(e_i e_i^\top-e_j e_j^\top)\)), giving affine-hull dimension five for \(d\ne0\) and three for \(d=0\). For a normal \(m=(m_1,m_2,m_3)^\top\in S^2\) with \(m_1 m_2 m_3\ne0\), any symmetric matrix vanishing on \(m^\perp\) has the form \(m n^\top+n m^\top\) (\(n\in\R^3\)). If its diagonal vanishes, \(2m_i n_i=0\) for each \(i\) forces \(n=0\), so the three-dimensional pure-shear space injects into the three-dimensional space of forms on \(m^\perp\) (even at \(d=0\)). If instead \(m n^\top+n m^\top\) is diagonal, setting \(r_i=n_i/m_i\) gives \(m_i m_j(r_i+r_j)=0\) and hence \(r_i+r_j=0\) for all \(i\ne j\), which forces \(r_1=r_2=r_3=0\) and \(n=0\); thus the two-dimensional traceless diagonal space also injects upon restriction to \(m^\perp\).
\end{proof}

\subsection{Three-leaf and four-leaf metric sets and the six exceptional strata}
Let \(A,B\) be distinct compatible metrics of equal positive determinant and let \(n\ne0\) be either twin normal (not necessarily unit). With \(v=A^{-1}n\), define the quadratic arc
\begin{equation}
 L_n(A,B;f)=(1-f)A+fB-f(1-f)h\,n n^\top,\qquad
 h=\frac{v^\top(B-A)v}{(n^\top v)^2},\quad f\in[0,1].
 \label{eq:p3orth-chart}
\end{equation}
Aligning endpoint gradients as \(F\) and \(F+q n^\top\) gives \(\det(I+F^{-1}q n^\top)=1\), hence \(n^\top F^{-1}q=0\), and multiplying \(B-A=n(F^\top q)^\top+(F^\top q)n^\top+|q|^2 n n^\top\) by \(v=A^{-1}n\) leaves \(h=|q|^2\), verifying~\eqref{eq:p3orth-chart}. Because a common left proper rotation preserves every rank-one split inside a subtree,~\eqref{eq:p3orth-chart} applies recursively with independent branch choices at each internal node (when two child metrics coincide, equal-determinant proper gradients sharing that metric can differ by rank at most one only if their difference is zero, collapsing to their common metric).

\begin{theorem}[Dimensions of three- and four-leaf orthorhombic metric sets]\label{thm:p3orth-sheets}
For both six-well orthorhombic families, \(\dim\mathcal M_2=1\) and \(\dim\mathcal M_3=2\). Their variant-support structures and four-leaf dimensions satisfy:
\begin{enumerate}
\item Cube-diagonal wells admit genuine three-variant, three-leaf laminates for every distinct stretch triple, with at most one free volume fraction remaining once the inner twin branch is fixed. Face-diagonal wells admit genuine three-variant, three-leaf laminates if and only if the stretches satisfy \eqref{eq:p3orth-exception}, on which certain three-variant three-leaf charts have dimension two.
\item In the cube-diagonal family, \(\dim\mathcal M_4=2\) for all distinct stretch triples. In the face-diagonal family, \(\dim\mathcal M_4=2\) away from \eqref{eq:p3orth-exception} and \(\dim\mathcal M_4=3\) on \eqref{eq:p3orth-exception}. Both families admit balanced \((2+2)\) trees using four distinct variants; among those four-distinct balanced trees, the metric dimension is three precisely on the two face-diagonal strata \(dH=0\) and two everywhere else.
\end{enumerate}
\end{theorem}
\begin{proof}
Compatibility of \(L_n(A,B;f)\) with a pure third well \(K\) requires \(\det(L_n(A,B;f)-K)=0\). In a basis ending with \(n\), the tangential \(2\times2\) block is constant in \(f\), the mixed column is affine, and the \((3,3)\) entry is quadratic, so the determinant has degree at most two in \(f\). Similarly, outer compatibility of two simple twins has bidegree at most \((2,2)\) in their inner fractions, while an unbalanced \((1+(1+2))\) tree tests the determinant of a three-leaf metric minus a fourth pure well.

For cube-diagonal wells, parity on \(K_{3,3}\) makes every third distinct well \(K\) incompatible with one endpoint of an inner edge \(AB\), so \(\det(L_n(A,B;f)-K)\) is nonzero and fixes \(f\) to at most two values. Ordering squared stretches as \(q<p<r\) and pairing \(A=\operatorname{diag}(p,q,r)\), \(B=\operatorname{diag}(p,r,q)\) against \(K=\operatorname{diag}(q,p,r)\) gives the explicit interior root
\[
 f=\frac{2r(p-q)}{(r-q)(p+r)}\in(0,1),\qquad
 1-f=\frac{(q+r)(r-p)}{(r-q)(p+r)}\in(0,1).
\]
In the face-diagonal family, \(K_6\) connectivity makes every third distinct well \(K\) compatible with both \(A\) and \(B\), so \(\det(L_n(A,B;f)-K)\) factors as \(4f(1-f)\) times its midpoint value at \(f=\tfrac12\). Up to signed axis permutations, every inner edge reduces to \((1^+,1^-)\) or \((1^+,2^+)\) (branch one using \(x_1-x_2\), branch two using \(d(x_1+x_2)-2c x_3\) from Theorem~\ref{thm:p3orth-twins}). Symbolic factorization lists every midpoint factor that can vanish in the distinct-stretch domain:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Inner edge & Twin branch & Midpoint factors vanishing in distinct-stretch range\\
\midrule
\(1^+,1^-\) & either branch & \(d,\ H\)\\
\(1^+,2^+\) & branch one & \(H,\ H+2ac,\ H-2ac\)\\
\(1^+,2^+\) & branch two & \(d,\ d+2c,\ d-2c\)\\
\bottomrule
\end{tabular}
\end{center}
For example, branch two on \((1^+,2^+)\) against \(3^-\) has midpoint \(-(b+c)(d+c)^2(d-2c)/[2(a+b)]\) with positive denominator \(2(a+b)\) (all midpoint ratios and positive denominators are verified in the supplement). Off~\eqref{eq:p3orth-exception} no interior root exists, so every three-leaf face tree uses at most two variants.

To prove \(\dim\mathcal M_3=2\), note that any two compatible wells \(A,B\) share a common kernel line \(w\ne0\) of \(B-A\) annihilated by both linear factors of \(B-A\) and by \(n n^\top\) in~\eqref{eq:p3orth-chart}; every metric \(C\) generated from \(\{A,B\}\) satisfies \(Cw=Aw\) and \(\det C=\det A\), leaving at most \(6-3-1=2\) parameters. Dimension two is attained in both families by a two-variant re-entry tree \(ABA\): choose commuting wells \(A,B\) sharing one principal axis and exchanging the other two squared stretches, write \(B-A=n_1 p^\top+p n_1^\top\) in the active block, form the inner twin \(L_{n_1}(A,B;f)\), and return to \(A\) along the moving complementary twin normal \(n_2(f)=p-\tfrac12(1-f)h n_1\) obtained by factoring \(L_{n_1}(A,B;f)-A=f[n_1 n_2(f)^\top+n_2(f)n_1^\top]\). As \(f\to1\) (approaching the pure corner \(B\)), \(n_2(f)\to p\), so differentiating with respect to the inner and outer fractions at \(B\) recovers the two distinct terminal simple-twin tangents of \(AB\) (equal nonzero active diagonals, opposite nonzero off-diagonals), proving rank two on an open interior region.

For \(\mathcal M_4\) away from~\eqref{eq:p3orth-exception}, specializing either child of a balanced \((2+2)\) tree with at least three distinct variants to a pure endpoint yields either same-parity cube wells or a third distinct face well against an interior twin; thus the bidegree-\((2,2)\) outer determinant is not identically zero, cutting out at most a one-dimensional curve and giving \(\dim\le2\) with the outer fraction. In an unbalanced \((1+(1+2))\) tree, a three-variant cube inner tree has at most one parameter initially, whereas a two-variant \(ABA\) inner sheet reduces along its simple-twin boundary (where \(n_2(f)\) varies analytically up to the opposite pure endpoint) to the nonzero third-vertex polynomial \(\det(L_{n_1}(A,B;f)-K)\), preventing identical vanishing on the sheet. Hence \(\dim\mathcal M_4\le2\) in the cube family and off~\eqref{eq:p3orth-exception} in the face family.

Two-dimensional balanced sheets using \emph{four distinct variants} exist everywhere in both families. In the cube family, pair a twin exchanging axes \(1,2\) with its image under the proper cubic half-turn exchanging axes \(1,3\) at equal inner fraction \(f\); in the face family, pair the cross-axis twin \((1^+,2^+)\) at fraction \(f\) with its ordered image \((1^-,2^-)\) at the \emph{same} fraction \(f\) under the half-turn \(Q=\operatorname{diag}(-1,-1,1)\) about axis~\(3\) (equivalently \((2^-,1^-)\) at fraction \(1-f\)). Because \(C\) and \(Q^\top C Q\) agree on the plane perpendicular to the half-turn axis, the outer fraction is free; near the pure corner, the two cube derivatives act on different off-diagonal pairs, while in the face construction the inner normal \(e_1-e_2\) gives a nonzero \((1,3)\) derivative and the outer derivative acts strictly in the \((2,3)\) block, confirming rank two.

It remains to analyze~\eqref{eq:p3orth-exception}. Setting \(x=c/b\) with \(0<|x|<1\), \(a/b>0\), and \(a/b\ne1\pm x\), the six factors in~\eqref{eq:p3orth-exception} correspond to the positive branches
\[
 \frac{a}{b}\in\left\{1,\ 1-x^2,\ 1+2x,\ 1-2x,\ \frac{1-x^2}{1+2x},\ \frac{1-x^2}{1-2x}\right\}
\]
(where \(1\pm2x\) and \((1-x^2)/(1\pm2x)\) require \(1\pm2x>0\) to keep \(a/b>0\), and formal intersections at \(x=\pm4/5\) have \(a/b=-3/5<0\) outside the positive domain); direct comparison confirms that all six physical surfaces are pairwise disjoint. On \(d=0\) (\(a=b\)), the four wells \(2^\pm,3^\pm\) share their tangential metric on \(e_1^\perp\); on \(d=2c\) (\(a=b+2c\)), the three wells \(1^+,2^+,3^-\) share their tangential metric on \((1,1,-1)^\perp\), and relabeling face diagonals covers \(d=-2c\). Because \(F\mapsto(\det F)F^{-\top}\) is affine along every rank-one segment (by the \(2\times2\) cofactor minor expansion), equal-determinant inversion \(F\mapsto F^{-\top}\) maps binary laminate trees bijectively onto reciprocal-stretch trees, carrying \(d=0,d=\pm2c\) onto \(H=0,H=\pm2ac\).

When three wells share a plane (normalized to \(e_3^\perp\) after right-multiplying by one reference inverse gradient and rotating frames), their aligned gradients are \(I+u e_3^\top\) (\(u\in e_3^\perp\)) with noncollinear horizontal shear vectors (verified by restricting \((A_i-A_j)n\) to \(n^\perp\)), whose convex hull forms a two-dimensional three-variant three-leaf sheet. Taking \(u,v\) on two nonparallel edges of that shear triangle and mixing along their alternative outer twin normal (horizontal part \(u-v\)) at fraction \(s\in(0,1)\) gives upper-left \(2\times2\) metric block
\[
 I_2-s(1-s)h'(u-v)(u-v)^\top,\qquad h'=\frac{4}{4+|u-v|^2}>0.
\]
From this metric one recovers the parameters finite-to-one in four ordered steps: (i)~the rank-one deficit direction fixes the direction of the secant line through \(u,v\); (ii)~for unit horizontal \(t\perp(u-v)\), the mixed entry \(t^\top C e_3=t^\top u=t^\top v\) fixes the secant line's intercept; (iii)~transverse intersection of that secant line with the two chosen triangle edges uniquely recovers \(u\) and \(v\) (and hence \(|u-v|\) and \(h'\)); and (iv)~the deficit eigenvalue \(s(1-s)h'|u-v|^2\) then determines \(s\) up to \(s\leftrightarrow1-s\). This proves \(\dim\mathcal M_4=3\) on \(d=\pm2c\) (via shared-variant balanced trees), on \(d=0\) (using two disjoint edges of the four-well set \(2^\pm,3^\pm\), hence four distinct variants), and by \(F\mapsto F^{-\top}\) on \(H=\pm2ac\) and \(H=0\). Because on \(d=\pm2c\) and \(H=\pm2ac\) each inner twin branch admits at most one external variant with zero midpoint and the six strata are disjoint, four-distinct balanced outer determinants remain proper there, restricting three-dimensional four-distinct balanced sheets to \(dH=0\). Three continuous fractions bound \(\dim\mathcal M_4\le3\) everywhere.
\end{proof}

\subsection{Finite-strain positive-measure compatibility thresholds}
\begin{theorem}[Finite-strain positive-measure threshold]\label{thm:p3orth-threshold}
At any fixed triple of pairwise distinct positive stretches \((\alpha,\beta,\gamma)\), the compatibility locus \(\mathcal C_{r,s}\subset S^2\times\SO\) (\(1\le r,s\le4\)) has positive product measure \(\mathbb P(\mathcal C_{r,s})>0\) if and only if, up to exchanging \(r\) and \(s\),
\[
 r,s\ge2,\quad \max(r,s)\ge3,
 \qquad\text{or}\qquad
 \{r,s\}=\{1,4\}\ \text{on the face-diagonal locus \eqref{eq:p3orth-exception}}.
\]
Every positive-measure class contains a nonempty open subset of \(S^2\times\SO\).
\end{theorem}
\begin{proof}
We first show \(\dim\mathcal C_{r,s}\le4<5\) whenever \(\{r,s\}=\{1,k\}\) with \(\dim\mathcal M_k\le2\) or \(\{r,s\}=\{2,2\}\). Pair a pure simple-spectrum well \(A\) against an algebraic sheet \(\mathcal S\) with \(\dim\mathcal S\le2\). Unless \(C\in\mathcal S\) is scalar matching an eigenvalue of \(A\), a signed eigenframe permutation avoids all eigenvalue coincidences, so \(\det(A-R^\top C R)=0\) cuts out at most a two-dimensional rotation set per \(C\): nonzero singular differences yield at most two normals \(m\), giving dimension at most \(\dim\mathcal S+2+0\le4\); on the equality stratum \(R^\top C R=A\), simple spectrum of \(A\) permits only finitely many rotations \(R\) per \(C\in\mathcal S\) while \(m\in S^2\) is free, giving dimension at most \(\dim\mathcal S+0+2\le4\); and a scalar \(C=\lambda I\) matching an eigenvalue of \(A\) fixes \(C\) to at most three points with rank-two \(A-\lambda I\) (at most two normals \(m\)) and free \(R\in\SO\), giving \(0+3+0=3\le4\).

For two simple-twin curves (\(\{r,s\}=\{2,2\}\)), simple endpoint spectra restrict repeated eigenvalues to finitely many fractions on each curve. Away from repeated eigenvalues, nonzero differences give dimension at most \(1+1+2+0=4\) and equal metrics \(R^\top D R=C\) give at most \(1+1+0+2=4\) (indeed at most \(3\) after equating their nonconstant quadratic traces). One repeated-spectrum fraction against a generic fraction gives at most \(0+1+3+0=4\) for nonzero differences, while equal repeated nonscalar spectra fix both fractions to finite sets with one-dimensional \(\SO\) stabilizer (\(0+0+1+2=3\)). No simple twin passes through a scalar \(\lambda I\) in its interior: rescaling by \(\lambda^{-1/2}\) would reduce equal-determinant, equal-norm endpoints to \(I\pm q n^\top\) (\(q\perp n\ne0\)), whose metrics share the eigenline \(q\times n\) without commuting, whereas cube wells commute, same-axis face wells commute, and distinct-axis face wells share no eigenline.

To construct an open set in \(\mathcal C_{2,3}\), evaluate the two-variant \(ABA\) re-entry sheet along its simple-twin boundary arc \(AB\), diagonalized in its principal frame as \(C=\operatorname{diag}(u,v,w)\) where \(w\) is the fixed inactive squared stretch and \(u,v,w\) are distinct near the pure endpoint. There the two sheet derivatives (with moving re-entry normal \(n_2(f)\)) span the active fixed-determinant tangent plane with basis \(D=\operatorname{diag}(u,-v,0)\) and \(K=e_1 e_2^\top+e_2 e_1^\top\), while a simple-twin tangent \(D_0\) on the first grain has nonzero \(K\)-component near the endpoint. For generic \(t=(x,y,z)^\top\) and \(\ell=t\times Ct\) spanning \(m^\perp\) (\(m\parallel t\times\ell\)), \(C|_{m^\perp}\) is diagonal in \(\{t,\ell\}\), and the half-turn \(R_0\in\SO\) about \(t\) preserves \(C|_{m^\perp}\) while flipping mixed \((t,\ell)\) responses. Up to sign and nonzero basis scaling, the \(3\times3\) fraction Jacobian splits into \(2(t^\top D_0\ell)\) times the diagonal-response minor of \((D,K)\),
\[
 2wxyz^2(u-v)\bigl[(u-w)x^2+(v-w)y^2\bigr],
\]
both generically nonzero since \(t^\top K\ell=z[(u-w)x^2-(v-w)y^2]\) and \(t^\top D\ell\propto xyz\). Because \(\SO\) perturbations around \(R_0\) span all three tangential metric entries on generic planes (via nonzero normal couplings \(t^\top Cm,\ell^\top Cm\) and unequal tangential eigenvalues), perturbing \(R\) pushes the outer re-entry weight into the interior of the \(ABA\) sheet with invertible fraction Jacobian, yielding an open set in \(\mathcal C_{2,3}\) by the implicit function theorem.

On each exceptional face-diagonal stratum~\eqref{eq:p3orth-exception}, smooth three-dimensional four-leaf sheets inside the \emph{five}-dimensional constant-determinant hypersurface of \(\mathrm{Sym}^+(3)\) approach a pure well \(A\). At any regular sheet point, congruence sends the ambient fixed-determinant tangent space to \(\mathrm{Sym}_0(3)\), inside which the three-dimensional sheet tangent subspace \(\mathcal T\) must contain an invertible matrix: if every matrix in \(\mathcal T\) were singular, scaling and diagonalizing a rank-two member as \(E=\operatorname{diag}(1,-1,0)\) and expanding \(\det(E+sB)=0\) for \(B\in\mathcal T\) would force \(B_{33}=0\), \(B_{13}^2=B_{23}^2\) (fixing one sign across \(\mathcal T\)), and \(2B_{12}B_{23}^2=0\), confining \(\mathcal T\) to dimension at most two. Thus singular forms cut out at most a curve in \(\mathbb P(\mathcal T)\), each vanishing on at most two planes, so restricting \(\mathcal T\) to \(m^\perp\) has rank three on an open dense set of normals \(m\). Fix a compact patch \(U\subset S^2\) of generic normals with nonempty interior on which the pure orbital submersion \(R\mapsto T_m^\top R^\top A R T_m\in\mathrm{Sym}(2)\) contains a ball of uniform radius \(\eta>0\) around \(T_m^\top A T_m\), choose a regular four-leaf sheet point \(C\) with \(\|C-A\|<\eta\) (so \(\|T_m^\top(C-A)T_m\|\le\|C-A\|<\eta\) for every \(m\in U\)), and pick \(m\in U\) where \(\mathcal T|_{m^\perp}\) has rank three; matching via \(R\) near \(I\) and applying the implicit function theorem yields an open set in \(\mathcal C_{1,4}\).
\end{proof}

\subsection{Straight-ray small-strain asymptotics and the resonance dichotomy}
We now analyze the small-strain limit along straight principal-stretch rays
\[
 (\alpha,\beta,\gamma)=(1+\eps A,\,1+\eps B,\,1+\eps C_*),\qquad \eps\to0,
\]
with fixed pairwise distinct strain rates \(A,B,C_*\in\R\). Restricting to straight stretch rays is essential: along a curved path such as \((\sqrt{1+4\eps},\sqrt{1+2\eps},\sqrt{1-2\eps})\), the initial rates \((2,1,-1)\) violate \(2A=B+C_*\), yet the path remains identically on the exceptional surface \(d=2c\) and retains uniformly positive \(\mathcal C_{2,3}\) measure for small \(\eps\ne0\) (with regular-chart fraction determinant \(16\) and rotation factors \(-7/8,\,9/8,\,31/21\) in the archived supplement).

\begin{proposition}[Straight-ray small-strain survival and resonance dichotomy]\label{prop:p3orth-limit}
Fix pairwise distinct strain rates \(A,B,C_*\) and let \((\alpha,\beta,\gamma)=(1+\eps A,1+\eps B,1+\eps C_*)\):
\begin{enumerate}
\item In both six-well orthorhombic families, \(\liminf_{\eps\to0}\mathbb P(\mathcal C_{2,4})>0\).
\item In the cube-diagonal family, if the middle strain rate differs from the arithmetic mean of the extreme two, then \(\mathbb P(\mathcal C_{2,3})\to0\) and \(\mathbb P(\mathcal C_{3,3})\to0\) as \(\eps\to0\); at resonance (middle strain rate equal to that mean), both probabilities have strictly positive lower limits as \(\eps\to0\).
\item In the face-diagonal family, if \(2A\ne B+C_*\), then \(\mathbb P(\mathcal C_{2,3})\to0\) and \(\mathbb P(\mathcal C_{3,3})\to0\) as \(\eps\to0\); at the resonance \(2A=B+C_*\), both \(\mathbb P(\mathcal C_{2,3})\) and \(\mathbb P(\mathcal C_{3,3})\) have strictly positive lower limits as \(\eps\to0\).
\end{enumerate}
All probabilities in this statement possess one-sided limits as \(\eps\to0^+\) and \(\eps\to0^-\).
\end{proposition}
\begin{proof}
In~\eqref{eq:p3orth-chart}, the product \(h\,n n^\top\) is invariant under rescaling \(n\) (even when an unnormalized algebraic normal has \(h=O(1)\)): choosing a unit normal \(\hat n\) and orthonormal basis \(T\) of \(\hat n^\perp\), setting \(P_0=T^\top A T\) and \(\ell=T^\top(B-A)\hat n\), shared tangential blocks and equal determinants give \(\hat h=\ell^\top P_0^{-1}\ell\). By induction over bounded leaf depth (\(\le4\)), \(P_0=I_2+O(|\eps|)\) is uniformly well conditioned and \(\ell=O(|\eps|)\), so \(\hat h\,\hat n\hat n^\top=O(\eps^2)\) and \((C-I)/(2\eps)\) becomes affine in the leaf masses (multi-affine in the node fractions) at first order. In the cube family, dividing a three-distinct-variant determinant by \((2\eps)^3\) leaves a nonzero first-order endpoint, restricting limiting inner fractions to a finite set so that all limiting three-leaf metrics lie on finitely many line segments (either pure twin edges or segments joining a mixed inner twin \(X\) to a pure third well \(K\)). In the face family, no straight ray with \(B\ne C_*\) stays on~\eqref{eq:p3orth-exception} because Taylor-expanding \((1+\eps A)^{2\sigma}-[k(1+\eps B)^{2\sigma}+(1-k)(1+\eps C_*)^{2\sigma}]\) at \(A=kB+(1-k)C_*\) leaves second-order coefficient \(\propto k(1-k)(B-C_*)^2\ne0\) for \(k\in\{-1/2,1/2,3/2\}\); hence limiting face three-leaf metrics collapse onto single-edge twin segments.

Away from resonance, no limiting segment contains a scalar matrix in its interior: cross-axis face segments carry two nonzero off-diagonal shears throughout \((0,1)\); same-axis face segments or long cube edges pass through a scalar midpoint only at their respective resonances; and on any cube segment from a mixed twin \(X\) to a pure well \(K\), \(\det(X-K)=0\) locks one diagonal coordinate along the entire segment to a pure strain rate of \(K\), which could match a scalar matrix only if that variant rate equaled the arithmetic mean of the other two (again the excluded cube resonance). All nonresonant limiting segments also have distinct eigenvalues away from finitely many points, so the two-curve incidence bound of Theorem~\ref{thm:p3orth-threshold} bounds the limiting locus to dimension at most four (hence Haar-null), and compactness yields \(\mathbb P(\mathcal C_{2,3})\to0\) and \(\mathbb P(\mathcal C_{3,3})\to0\). For fixed \((m,R)\), semialgebraicity in \(\eps\) makes the compatibility indicator constant on \((0,\eps_0)\) and \((-\eps_0,0)\), giving all one-sided limits by bounded convergence.

At resonance, dividing all stretches by the inactive middle stretch \(1+\eps M\) reduces both resonant families in their commuting frame to active pure blocks \(A_0=\operatorname{diag}((1+t)^2,(1-t)^2)\), \(B_0=\operatorname{diag}((1-t)^2,(1+t)^2)\), and inactive stretch \(1\), with \(t=\eps d_0/(1+\eps M)\). Forming the inner twin along \(n_+=(1,1)^\top\) at fraction \(f\) and returning toward \(A_0\) along the complementary normal \(n_o\) with inner weight \(\lambda\in(0,1)\) gives
\[
 n_o=\begin{pmatrix}1\\-1\end{pmatrix}+\frac{2(1-f)t}{1+t^2}\begin{pmatrix}1\\1\end{pmatrix},\qquad
 h_o=\frac{8f^2 t^2(1+t^2)}{(1-t^2)^2+4f^2 t^2}.
\]
Substituting \(\lambda f=\tfrac12+\tfrac14 tx\), subtracting \(I_3\), and dividing by \(t^2\) yields a rational chart smooth across \(t=0\), with \(t=0\) active \(2\times2\) block and inactive \((3,3)\) entry
\[
 \begin{pmatrix}-1-x & 8f-6\\ 8f-6 & -1+x\end{pmatrix},\qquad 0,
\]
matching the simple-twin limit (mixed entry \(-2\)) at \((x,f)=(0,\tfrac12)\), where \(C_0=(-I_2-2(e_1e_2^\top+e_2e_1^\top))\oplus 0\). In the unnormalized basis \(z=(1,2,3)^\top\), \(\ell=z\times C_0 z\) with normal \(N=z\times\ell\) and half-turn reflection about \(z\), the \(3\times3\) determinant of the simple \(x\)-derivative and reflected \((x,f)\)-derivatives is \(943{,}488\), while \(z^\top C_0 N\), \(\ell^\top C_0 N\), and the unit-tangent eigenvalue gap are \(-405\), \(756\), and \(-377/210\). Perturbing \(R\) pushes \(f\) into \((1/2,1)\) (so \(\lambda\in(0,1)\) for small \(|t|>0\)), and the implicit function theorem supplies a fixed open patch in \(\mathcal C_{2,3}\subset\mathcal C_{3,3}\) for all small \(t\ne0\).

To prove \(\liminf_{\eps\to0}\mathbb P(\mathcal C_{2,4})>0\) universally, use the fixed-axis cubic half-turn four-distinct balanced sheet \((1^+,2^+)/(1^-,2^-)\) (or the cube half-turn sheet), whose rescaled equations \((C-I)/(2\eps)\) are smooth across \(\eps=0\). At a first-order simple-twin boundary point \(C\) with inner derivative \(D\) and first-order outer response \(V=Q^\top C Q-C\), taking a short cube edge with extreme inactive rate (swapping inactive and active axes via \(Q\)) or a same-axis face edge when \(2A\ne B+C_*\) (swapping the singleton axis with another cubic axis) diagonalizes \(C,D\) simultaneously with zero inactive entry in \(D\) and nonzero inactive entry in \(V\); near a pure endpoint \(D\notin\operatorname{span}(I,C)\) makes \(t^\top D\ell\ne0\) generically, and sending \(t\) toward the inactive axis confirms a nonzero diagonal-response minor of \((D,V)\). In the resonant face case \(2A=B+C_*\), normalizing shear on the axis-\(3\) cross-axis construction gives \(C=\tfrac14(3S_{23}+S_{13})\), \(D=S_{13}-S_{23}\), and \(V=-2C\) (\(S_{ij}=e_i e_j^\top+e_j e_i^\top\)), yielding fraction determinant \(3{,}024\) at \(t=(1,2,3)^\top\) in \(\{t,t\times Ct\}\) with nonzero rotation factors. Applying the implicit function theorem across \(\eps=0\) yields a uniform open patch in \(\mathcal C_{2,4}\).
\end{proof}

\subsection{Testing measured Cu--Al--Ni and Ti--Ni--Cu inputs against the exceptional strata}
Writing \(P=\beta^2\) and \(Q=\gamma^2\) with \(a=\alpha^2\), the six exceptional equations~\eqref{eq:p3orth-exception} take the parent-scale-free form
\[
 a^\sigma=k P^\sigma+(1-k)Q^\sigma,\qquad
 k\in\bigl\{-\tfrac12,\,\tfrac12,\,\tfrac32\bigr\},\quad \sigma\in\{-1,+1\}.
\]
Exact rational interval subtraction strictly excludes zero on all six equations across the entire Otsuka--Shimizu \(\pm1\sigma\) lattice box of \(\gamma_1'\) Cu--Al--Ni (Section~\ref{sec:experiments}), as well as at each of the two discrete B19 Ti--Ni--Cu diffraction point cells evaluated in this paper (the primary \(273\text{ K}\) \(\mathrm{Ti}_{49.6}\mathrm{Ni}_{40.4}\mathrm{Cu}_{10}\) cell \cite{kimura} and the near-\(M_s\) \(\mathrm{Ti}_{50}\mathrm{Ni}_{40}\mathrm{Cu}_{10}\) tabulation \cite{nam,pushin}; note that these two Ti inputs are point cells from different specimens and temperatures rather than an alloy-wide box). For every input in that Cu--Al--Ni box and at both stated Ti--Ni--Cu cells, \(\dim\mathcal M_4=2\) holds: under \(\mathbb P\), \(\mathcal C_{1,4}\) has measure zero whereas \(\mathcal C_{2,3}\) contains an open set, although special mirror-symmetric bicrystals can lie in measure-zero matching loci. Figure~\ref{fig:graphs} summarizes both twin graphs and the low-leaf metric dimensions.

\begin{figure}[htbp]\centering
\includegraphics[width=.9\linewidth]{figures/twins.pdf}
\caption{Twin connectivity graphs for pairwise distinct positive stretches. Each edge represents two signed twin branches counted once per unordered variant pair. Cube-diagonal vertex labels indicate the coordinate ordering of the three squared stretches; face-diagonal vertex labels indicate the singleton cubic axis and the sign of its complementary off-diagonal shear. The third four-leaf metric dimension occurs exclusively on the six exceptional face-diagonal surfaces \eqref{eq:p3orth-exception}.}\label{fig:graphs}
\end{figure}
% --- END INLINED sections/theory.tex ---
% --- BEGIN INLINED sections/uncertainty.tex ---
\section{Uniform exclusion, energy floors, and compatibility across measurement error balls}
\label{sec:uncertainty}

Continuing on the mathematical track, we quantify how experimental uncertainties in crystal orientations, interface inclination, and lattice parameters propagate into tangential metric mismatch and specified layer-energy densities. Let \(G_A,G_B\in\SO\) map laboratory vectors into the parent crystal frames of grains \(A\) and \(B\), and let \(n\in S^2\) denote a unit laboratory boundary normal. Because a common right rotation of both frames at fixed \(n\) rotates the plane inside grain \(A\), we define the physical geometry in grain-\(A\) coordinates by the unoriented plane normal \([m]\in\R\mathbb P^2\) (\(m=G_A n\)) and the relative crystal rotation \(R=G_B G_A^\top\in\SO\) (equivalently fixing \(G_A\) as gauge). Given angular radii \(\delta_R,\delta_n\ge0\) and a closed rectangular box of lattice parameters, the \emph{measurement error ball} \(\mathcal U\) allows the relative rotation to vary within geodesic angle \(\delta_R\) of \(R\), the unoriented grain-\(A\) plane normal to tilt through angle at most \(\delta_n\) from \(\pm m\), and both grains simultaneously to share any single actual lattice realization in the prescribed box. (If instead both laboratory grain frames vary independently within angle \(b\) and the laboratory normal within angle \(c\), the direct scalar angular perturbation penalty in~\eqref{eq:ball-gap} is \(2b+2c\), whereas an enclosing product ball in grain-\(A\) coordinates has radii \(\delta_R=2b\), \(\delta_n=b+c\).) Angles in analytical formulas below are in radians; sweep radii in prose and figures are quoted in degrees.

Each query on \(\mathcal U\) returns one of four logically distinct statuses:
\begin{enumerate}
\item \emph{Robust exclusion}: a strictly positive tangential metric floor holds for every input in \(\mathcal U\) and every admissible state in the tested pair of classes;
\item \emph{Robust compatibility}: for every input \(g\in\mathcal U\), there exists at least one admissible laminate state \(x(g)\) achieving zero tangential mismatch;
\item \emph{Certified mixed ball}: two certified inputs in \(\mathcal U\) yield opposite compatibility outcomes;
\item \emph{Unresolved}: recorded only after checking uniform exclusion, uniform Brouwer existence, and pure-cap mixed witnesses without deciding the entire ball \(\mathcal U\) (note that both uniform tests necessarily fail on every mixed ball as well).
\end{enumerate}

\subsection{Variant-count-independent polyconvex defect and uniform metric exclusion}
Write \(M_i=U_i^2\) for the pure well metrics. At fixed distinct lattice parameters, let \(0<L<H\) be the minimum and maximum squared principal stretches among the wells (excluding exact isotropy \(D=0\), where common pure metrics match trivially), and set \(D=H-L>0\) and
\[
 \sigma=\frac{\sqrt H-\sqrt L}{\sqrt H+\sqrt L}.
\]
Crucially, the number of martensitic variants does not enter \(D\) or \(\sigma\).

\begin{lemma}[Covariance defect of an equal-determinant polyconvex barycentre]\label{lem:ball-defect}
Let \(F\) belong to the polyconvex hull \(K^{\pc}\) of a finite family of positive-determinant wells sharing a common determinant and extreme squared principal stretches \(0<L<H\). Then some probability weight vector \(p=(p_i)\) in the minor representation of \(F\) satisfies the Loewner inequalities
\[
 0\preceq \overline M-F^\top F\preceq D\sigma\,I,
 \qquad \overline M=\sum_i p_i M_i.
\]
For a finite binary rank-one laminate, the same bounds hold with \(p\) equal to its actual variant volume fractions.
\end{lemma}
\begin{proof}
Write \(C=F^\top F\). Choose a convex minor representation of \((F,\operatorname{cof}F,\det F)\) on the wells with common weights \(p_i\) (for a laminate, null-Lagrangian minor linearity gives the actual variant masses). Because all wells share the same positive determinant, \(\operatorname{cof}F=(\det F)F^{-\top}\); applying Jensen's operator-convexity inequality \(X\mapsto X^\top X\) to \(F=\sum_i p_i F_i\) gives \(C\preceq\overline M\), while applying it to \(\operatorname{cof}F=\sum_i p_i\operatorname{cof}F_i\) gives \(C^{-1}\preceq\sum_i p_i M_i^{-1}\). On \([L,H]\), concavity of \(-1/x\) gives \(x+LH/x\le L+H\), so \(M_i^{-1}\preceq(LH)^{-1}((L+H)I-M_i)\). Averaging against \(p\) and inverting the positive definite matrix \((L+H)I-\overline M\) reverses the Loewner order to yield
\[
 C\succeq LH\bigl((L+H)I-\overline M\bigr)^{-1}.
\]
Maximizing \(g(x)=x-LH/(L+H-x)\) over \(x\in[L,H]\) attains its unique maximum at \(x=L+H-\sqrt{LH}\), where \(g(L+H-\sqrt{LH})=(\sqrt H-\sqrt L)^2=D\sigma\).
\end{proof}

Normalize each pure metric to \(A_i=(M_i-L I)/D\), which has spectrum in \([0,1]\). In a cubic-to-tetragonal crystal with \(D>0\), \(A_i=e_i e_i^\top\) under axial extension (\(c>a\)) and \(A_i=I-e_i e_i^\top\) under axial compression (\(c<a\)), independently of the stretch magnitude. In a cubic-to-orthorhombic crystal whose three principal stretches keep a strict ordering across the lattice box, \(A_i\) depends affinely on the shared middle-stretch ratio \(r=(M_{\mathrm{mid}}-L)/D\in(0,1)\). Enclosing \(r\) in \([r_0-e,\,r_0+e]\) (with \(e=0\) in the tetragonal case), let \(D_->0\) bound \(D\) from below and \(\sigma_+\) bound \(\sigma\) from above across the box.

\begin{theorem}[Uniform tangential metric exclusion]\label{thm:ball-exclude}
At the central shape ratio \(r_0\) and central configuration \((m,R)\), project the normalized pure metrics \(A_i\) onto the central two-dimensional tangent plane. Suppose that for every permitted pair of support faces of the two variant-mass simplices there exists a \(2\times2\) real symmetric matrix \(W\) (possibly face-dependent) with nuclear norm \(\|W\|_*\le1\) such that the minimum of \(\tr(W\,\cdot)\) on the first projected face exceeds the maximum on the second projected face by at least \(s\). Then throughout the error ball \(\mathcal U\) (with shared actual lattice realization in both grains), the \(2\times2\) tangential metric mismatch \(\Delta C_{\tan}\) satisfies
\begin{equation}\label{eq:ball-gap}
 \|\Delta C_{\tan}\|_F\ge\|\Delta C_{\tan}\|_{\mathrm{op}}\ge D_-\bigl[s-e-\sigma_+-\delta_R-2\delta_n\bigr]_+,
\end{equation}
where \([z]_+=\max(z,0)\). For two pure supports \((E_1,E_1)\), one may set \(\sigma_+=0\).
\end{theorem}
\begin{proof}
Because both grains share the actual ratio \(r\) at each point of \(\mathcal U\), shifting from \(r_0\) to \(r\) changes the normalized tangential barycentre difference by \((r-r_0)(P_A-P_B)\), where \(0\preceq P_A,P_B\preceq I_2\) are projected averages of middle-eigenspace projectors, giving operator norm at most \(e\). By Lemma~\ref{lem:ball-defect}, both normalized tangential defects lie in \([0,\sigma_+ I_2]\), so their difference has operator norm at most \(\sigma_+\) (and is zero on pure states). For any symmetric \(S\) with spectrum in \([0,1]\), writing \(S=\tfrac12 I+(S-\tfrac12 I)\) and using \(\|Q-I\|_{\mathrm{op}}\le\theta\) for a rotation \(Q\in\SO\) of angle \(\theta\) gives \(\|Q^\top S Q-S\|_{\mathrm{op}}\le\theta\). Transporting the tangent plane in grain \(A\) through angle at most \(\delta_n\) acts on both crystals (\(2\delta_n\)), while varying the relative rotation costs at most \(\delta_R\) on grain \(B\). Nuclear--operator duality and \(D\ge D_-\) give~\eqref{eq:ball-gap}.
\end{proof}

In our certifier, testing \(K^{\pc}\) allows the full variant-mass simplex, while testing \(E_3^{\lam}\) allows all three-variant mass triples unless two-variant collapse is certified throughout the lattice box (as holds in tetragonal crystals and in our off-exceptional face-diagonal boxes). On a simple-twin side \(E_2\), we tighten~\eqref{eq:ball-gap} by enclosing the normalized quadratic arc \(C(f)=(1-f)A_i+f A_j-f(1-f)T\) on three equal subintervals \([l,u]\subseteq[0,1]\) per signed twin branch: in the quadratic Bernstein basis on \([l,u]\), \(C(f)\) lies in the convex hull of \(C(l)\), \(C(l)+\tfrac12(u-l)C'(l)\), and \(C(u)\), while the interval operator radius of \(T\) enters with weight \(f(1-f)\le\tfrac14\). Both grain orders are tested for every asymmetric support pair.

\subsection{Brouwer fixed-point existence across the error ball}
To certify uniform existence across \(\mathcal U\), suppose grain \(A\) has an available simple-twin branch (parameterized by \(f\in[0,1]\)) and grain \(B\) has three distinct wells \(i,j,k\) such that a proper cubic half-turn \(Q\in\SO\) fixes \(M_i\) and exchanges \(M_j\) with \(M_k\), and in addition the pair \((M_i,M_j)\) admits a simple twin (yielding \(1\) triple in tetragonal crystals, \(20\) triples in face-diagonal orthorhombic crystals, and \(0\) in cube-diagonal crystals). Applying \(Q\) to an \(ij\) twin of fraction \(t\in[0,1]\) produces an \(ik\) twin at the same fraction \(t\) sharing the metric on the plane normal to the half-turn axis; Mallard's type-I outer connection at fraction \(u\in[0,1]\) then sweeps out the full mass triangle \((p_i,p_j,p_k)=(1-t,\,t(1-u),\,tu)\) continuously in \((t,u)\in[0,1]^2\)---extending continuously across the collapsed edge \(t=0\), where both child metrics converge uniformly to \(M_i\) independently of \(u\). Together with \(f\in[0,1]\) on grain \(A\), this defines a continuous map on the three-parameter prism \(\mathcal P=[0,1]\times\Delta_2\).

\begin{proposition}[Uniform existence via Brouwer continuation on a prism]\label{prop:ball-exist}
Under the frame and shared-lattice hypotheses of Theorem~\ref{thm:ball-exclude}, assume an available simple-twin arc in the first grain and an available cubic-half-turn three-well sheet in the second grain as constructed above. Represent \(2\times2\) tangential matrices in coordinates \((M_{11},M_{22},M_{12})\in\R^3\) (where a dual row \((a,b,c)\) corresponds to \(\left(\begin{smallmatrix}a & c/2\\ c/2 & b\end{smallmatrix}\right)\)) and let \(L_0\colon\mathcal P\to\R^3\) be the central affine normalized mass-barycentre difference on \(\mathcal P=[0,1]\times\Delta_2\). If \(J=dL_0\) is invertible, \(x_0=L_0^{-1}(0)\) lies in the interior of \(\mathcal P\), and each of the five affine prism slacks \(h_m(x)\ge0\) (\(m=1,\dots,5\)) satisfies
\[
 h_m(x_0)>\bigl\|(dh_m)J^{-1}\bigr\|_*\,(e+\sigma_++\delta_R+2\delta_n),
\]
then for every input \(g\in\mathcal U\) there exists at least one \(x(g)\in\mathcal P\) realizing an exact stress-free \((E_2,E_4^{\lam})\) tangential metric match.
\end{proposition}
\begin{proof}
For any fixed admissible input \(g\in\mathcal U\), let \(L\colon\mathcal P\to\R^3\) denote the exact normalized tangential metric difference of the constructed laminate pair. Continuity of the half-turn sheet down to \(t=0\) makes \(\Phi(x)=x_0-J^{-1}(L(x)-L_0(x))\) continuous on the compact convex prism \(\mathcal P\). Lemma~\ref{lem:ball-defect} and the perturbation bounds of Theorem~\ref{thm:ball-exclude} give \(\|L(x)-L_0(x)\|_{\mathrm{op}}\le e+\sigma_++\delta_R+2\delta_n\) on \(\mathcal P\), so nuclear--operator duality ensures \(h_m(\Phi(x))>0\) for all \(m=1,\dots,5\). Thus \(\Phi(\mathcal P)\subseteq\mathcal P\), and Brouwer's fixed-point theorem yields \(x(g)\in\mathcal P\) with \(L(x(g))=0\) for each \(g\in\mathcal U\), without asserting uniqueness or continuity of \(g\mapsto x(g)\).
\end{proof}

\subsection{Constitutive layer-energy floors and the 19,200-test sensitivity census}
Translating a metric floor into an energy density requires specifying a constitutive layer model. For coherent, equal-volume flat isotropic layers (shear modulus \(\mu\), Poisson ratio \(\nu=0.30\)) with free mean strain, plane-stress traction elimination gives
\[
 B(M)=\frac14\Bigl(\|M\|_F^2+\frac37(\tr M)^2\Bigr).
\]
We archive two linear-elastic reference densities (\(1\text{ GPa}=10^6\text{ kJ\,m}^{-3}\); the MPa API field expresses energy density in \(10^3\text{ kJ\,m}^{-3}\)): (i)~a Green-strain penalty \(\mu B(\Delta C_{\tan}/2)\), bounded below by \(\mu d^2/16\) whenever \(\|\Delta C_{\tan}\|_F\ge d\); and (ii)~a separate linear-eigenstrain slab model averaging \(U_i-I\) over variant masses, using \(0\le(v-l)/(h-l)-(v^2-l^2)/(h^2-l^2)\le\sigma/4\) on \([l,h]=[\sqrt L,\sqrt H]\) (and rationalizing \(\sqrt{H_-}-\sqrt{L_+}=(H_--L_+)/(\sqrt{H_-}+\sqrt{L_+})\) whenever outward-rounded square roots overlap on near-isotropic inputs). In our dimensionless tetragonal convention the repeated basal stretch is set to \(1\) (under a uniform stretch rescaling \(U_i\mapsto s U_i\), metric floors scale by \(s^2\), the quadratic Green penalty by \(s^4\), and the linear eigenstrain energy by \(s^2\)). Reference physical densities use illustrative moduli \(\mu=75\text{ GPa}\) (\BTO) and \(\mu=30\text{ GPa}\) (\FePd\ and both orthorhombic runs), paired with pure-variant trial upper bounds.

For a genuinely \emph{nonlinear} equal-volume coherent homogeneous layer pair satisfying \(W_g(F)\ge c\,\mathrm{dist}_F(F,\mathcal A_g)^2\) (\(c>0\)) relative to stress-free classes \(\mathcal A_A,\mathcal A_B\) whose squared gradient operator norms are bounded by \(H_+\), let \(x=\mathrm{dist}_F(F_A,\mathcal A_A)\), \(y=\mathrm{dist}_F(F_B,\mathcal A_B)\), and \(s=x^2+y^2\). Expanding Gram matrices along minimizing sequences gives \(d\le 2\sqrt{H_+}(x+y)+s\le 2\sqrt{2H_+ s}+s\), whence the equal-volume mean energy satisfies the rigorous lower bound
\[
 \tfrac12\bigl(W_A(F_A)+W_B(F_B)\bigr)\ge\tfrac12 c s\ge \frac{c}{2}\bigl(\sqrt{2H_++d}-\sqrt{2H_+}\bigr)^2.
\]
Inferring total stored energy in a thin foil or bulk polycrystal additionally requires its constitutive coercivity constant, anisotropy, loading, and boundary conditions.

We applied these certifiers to \(30\) three-dimensional facets from the \(1{,}000\)-facet measured parent-network atlas of \texttt{Small IN100} \cite{mtex} (\(24\) fixed random representative facets, \(4\) canonical one-way facets from \cite{paperone}, and \(2\) near-pure facets, records 522 and 834), crossed with \(4\) transferred stretch sets (\BTO\ \cite{fu}, \FePd\ \cite{cui}, \(\pm1\sigma\) Cu--Al--Ni \cite{otsuka}, and the \(273\text{ K}\) \(10\text{ at.\% Cu}\) Ti--Ni--Cu point cell \cite{kimura}), \(20\) pairs of relative-rotation and normal radii \((\delta_R,\delta_n)\in\{0^\circ,0.25^\circ,0.5^\circ,1^\circ,2^\circ\}\times\{0^\circ,1^\circ,2^\circ,3^\circ\}\), and \(8\) directed tests, totaling \(19{,}200\) tests (\(5{,}478\) decided---\(3{,}351\) exclusions, \(2{,}002\) uniform existences, \(125\) mixed---and \(13{,}722\) unresolved).

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/sensitivity.pdf}
\caption{Number of facets out of the \(24\)-facet representative parent-network sample with a certified uniform \((E_2,E_4^{\lam})\) existence certificate in at least one grain order across each \((\delta_R,\delta_n)\) ball. An entry of \(0\) indicates zero certified uniform-existence cases at those radii. All panels share the \(24\)-facet denominator and use each material's stated lattice input.}\label{fig:sensitivity}
\end{figure}

Figure~\ref{fig:sensitivity} counts representative facets (out of \(24\)) with a uniform \((E_2,E_4^{\lam})\) existence certificate in at least one direction. At \((\delta_R,\delta_n)=(0.25^\circ,1^\circ)\) (noting \(\delta_R=0.25^\circ\) is a relative-rotation radius; independent \(0.25^\circ\) per-grain errors with \(0.5^\circ\) relative allowance yield \(13,10,2,19\)), existence is certified in at least one order on \(18/24\) \BTO, \(11/24\) \FePd, \(3/24\) Cu--Al--Ni (all three positive/unresolved), and \(20/24\) Ti--Ni--Cu facets---including strict \emph{one-way} certification on \(8/24\) \BTO\ and \(4/24\) \FePd\ sample facets (plus canonical faces 251767 and 376846) and \emph{two-way} certification on \(18/24\) Ti--Ni--Cu facets. At \((0.25^\circ,2^\circ)\), uniform existence still closes on \(9/24\) \BTO, \(5/24\) \FePd, and \(5/24\) Ti--Ni--Cu facets, whereas at \((2^\circ,3^\circ)\) all \(24/24\) sample facets are unresolved in every material. On near-critical tetragonal transfers at \(\delta_R=0^\circ\), free spherical normal caps of radius \(1^\circ\) on record 522 and \(2^\circ\) on record 834 are certified \emph{mixed}, containing incompatible centers alongside exact pure-match normals at geodesic tilts \(0.456^\circ\) and \(1.411^\circ\).
% --- END INLINED sections/uncertainty.tex ---
% --- BEGIN INLINED sections/experiments.tex ---
\section{Retrospective audits of published microscopy traces and bicrystal datasets}\label{sec:experiments}

On the experimental track, we apply Section~\ref{sec:uncertainty} to published measurements on transforming crystals. In our base replay script (\texttt{verify\_experiments.py}), the complete primary predictor object \texttt{pred} is computed from geometry alone and hashed via SHA-256 before opening the published outcome file (whereas auxiliary cross-checks such as the directional Rayleigh bound on R3 and the steep-tilt and pore-witness comparisons run separately in \texttt{verify\_integrations.py}). Because the published microscopy outcomes were already known when this study was formulated (and the two narrowest four-leaf sheet checks were invoked by trace identifier), this comparison is a \emph{retrospective} audit rather than a prospective blind test, and grouped traces on one bent boundary or around one pore supply no statistical estimate of population prediction accuracy.

\subsection{Thin-foil STEM/TKD domain traces in barium titanate}
O'Reilly and coauthors acquired room-temperature pseudocubic TKD Euler angles (used as a parent-frame proxy in regions selected to explore domain continuity) and imaged ferroelectric/ferroelastic domain walls in \BTO\ thin foils by STEM \cite{oreilly}. From their Figures~3, 4(a), 4(d), and~6 we reconstruct seven directed trace records across four specimens: single boundaries in Figures~3 and~4(a), two segments (\(90^\circ\) and \(293^\circ\), differing by \(23^\circ\) as unoriented lines) along one curved boundary in Figure~4(d), and three boundaries surrounding a central pore in Figure~6. Holding the measured in-plane trace tangent \(T=(\cos\theta,\sin\theta,0)^\top\) fixed (with in-plane trace normal \(n_0=(-\sin\theta,\cos\theta,0)^\top\)), we test nominal vertical interfaces alongside through-foil tilt arcs rotating the interface about \(T\) through \(\pm2^\circ\), \(\pm5^\circ\), or \(\pm10^\circ\), paired with independent per-grain orientation caps of \(2^\circ\) or \(3^\circ\) (adopted as sensitivity radii from the \(2^\circ\)--\(3^\circ\) domain-wall trace agreement noted in \cite{oreilly}) and stretch ratio \(t=4.03/3.99\) or \([1.0095,1.0115]\).

With right-handed elementary rotations, the passive laboratory-to-crystal Bunge matrix is \(G=Z(-\phi_2)X(-\Phi)Z(-\phi_1)\). For candidate in-plane polar axes \(u,v\in S^2\) in laboratory coordinates (retaining the first two candidate axes even where one side appears monodomain), the printed trace-strain and normal-charge proxies are
\[
 \ell=\tfrac32\bigl\{(u\cdot T)^2-(v\cdot T)^2\bigr\},\qquad
 p=\bigl||u\cdot n_0|-|v\cdot n_0|\bigr|.
\]
Our coordinate reconstruction matches all sixteen main-text scalar values (\(8\) reported pairs) in \cite{oreilly} to three decimal places (maximum pre-rounding discrepancy \(<5\times10^{-4}\)), serving as a frame-convention check rather than sixteen independent trials. Table~\ref{tab:measured-bto} reports the joint bottleneck \(\min\max(|\ell|,p)\) over the two bijections of the first two candidate variants.

\begin{table}[tbp]\centering\small
\caption{Retrospective audit of seven \BTO\ traces from O'Reilly et al.\ \cite{oreilly}, listing ordered left--right grain pairs. ``Proxy score'' is the joint scalar bottleneck on the first two candidate variants; ``\(10^3\) gap'' is \(10^3\) times the nominal pure-pair Frobenius tangential metric floor (basal stretch set to \(1\)). In ``Orders,'' the two symbols test nominal vertical \((E_2,E_4^{\lam})\) compatibility first with the listed left grain simple and then with the right grain simple; a plus sign (\(+\)) certifies a permitted stress-free laminate role (not observed wall transmission) and a minus sign (\(-\)) certifies exclusion.}\label{tab:measured-bto}
\begin{tabular}{@{}lrrrrl@{}}\toprule
Trace (left--right) & \(\theta\) & Proxy score & \(10^3\) gap & Orders & Microscopy\\\midrule
3, G1--G2            & \(88^\circ\)  & .012 & .542 & \(-\, +\) & continuous\\
4(a), G1--G2         & \(113^\circ\) & .149 & 1.396 & \(+\, -\) & continuous\\
4(d), first, G3--G4  & \(90^\circ\)  & .558 & 6.623 & \(+\, -\) & one-sided domains\\
4(d), second, G3--G4 & \(293^\circ\) & .461 & 3.337 & \(+\, +\) & same interface\\
6, G1--G2            & \(52^\circ\)  & .464 & 4.278 & \(+\, -\) & discontinuous\\
6, G2--G3            & \(176^\circ\) & .107 & 1.376 & \(-\, +\) & needle terminations\\
6, G3--G1            & \(300^\circ\) & .233 & 3.060 & \(-\, +\) & continuous\\\bottomrule
\end{tabular}
\end{table}

Four specific findings emerge from the interval certificates:
\begin{enumerate}
\item \emph{Nominal \((E_2,E_4^{\lam})\) roles and curvature switching.} At nominal vertical inclination, all seven traces exclude \((E_1,E_1)\), \((E_2,E_2)\), and \((E_2,E_3)\) in both orders (where \(E_3\) is the two-variant hull of Companion Paper~1 \cite{paperone}). Six of the seven nominal traces admit \((E_2,E_4^{\lam})\) in one order only, while turning along the curved boundary of O'Reilly et al.'s Fig.~4(d) from \(90^\circ\) to \(293^\circ\) switches the nominal test from one-way to two-way. On the two narrowest exclusions---left-simple on Fig.~3 and on Fig.~6 (G2--G3)---preconditioning the three tangential equations \(c+Ax+r(x)=0\) on fraction boxes \(X\) via \(x\in-Hc+(I-HA)X-Hr(X)\) across all \(6\times24=144\) simple-twin/three-variant-sheet branch pairs from \cite{paperone} excludes \((E_2,E_4^{\lam})\) over the full interval \(t\in[1.0095,1.0115]\) at the reported orientations (whereas \((E_3,K^{\pc})\) can remain open).
\item \emph{Monodomain G3 in O'Reilly et al.'s Fig.~4(d): bounded-tilt exclusion versus unconstrained inclination.} In their Fig.~4(d), lamellar domains in G4 met an apparently monodomain G3 (while their Fig.~4(a) also showed \(180^\circ\) domains near needle tips). Within the tested near-vertical envelope---allowing \(3^\circ\) independent grain errors, \(\pm10^\circ\) through-foil tilt, and \(t\in[1.0095,1.0115]\)---a single G3 variant \(E_1\) is strictly excluded even against \(K^{\pc}\) in G4 on both segments. Neither of G3's two in-plane candidate variants can match \(K^{\pc}\) on either trace at \emph{any} trace-preserving inclination within \(3^\circ\) per-grain errors (their departures from orthogonality to every G4 cubic axis exceed \(11.35^\circ\) and \(8.67^\circ\), and all-tilt pure-pair gaps exceed \(14.22^\circ\) and \(7.04^\circ\) on the two segments). Allowing instead G3's third, out-of-plane variant \(V_3\) (\(27.68^\circ\) from the foil normal, normally suppressed in thin-foil in-plane models) and unconstrained steep tilts (\(+73.32^\circ\) and \(-72.18^\circ\)), one \(1.46^\circ\)-rotated G3 orientation matches the two segments against \emph{different} local G4 \(V_1/V_3\) simple-twin fractions (enclosing intervals \([0.870,0.878]\) and \([0.801,0.812]\) across \(t\in[1.0095,1.0115]\), which are disjoint). Thus, within the near-vertical envelope or under in-plane G3 polarization, coherent stress-free bulk monodomain matching is ruled out (leaving thin-foil surface relaxation or residual elastic strain; electrostatic screening shifts variant energetics without altering bulk face-metric equality), whereas 3D inclination and out-of-plane polarization mapping are needed to test steep-tilt alternatives.
\item \emph{Trace-locked pure-pair sensitivity.} Along the fixed-trace tilt arc \(n_\tau=n_0\cos\tau+e_z\sin\tau\), pure projected dyads match precisely when \(u\) aligns up to sign with \(v\) or \((I-2n_\tau n_\tau^\top)v\), reachable within independent \(\delta\)-caps whenever unsigned axis separation is at most \(2\delta\). Over \(\pm10^\circ\) tilt and \(\delta=3^\circ\) per grain, pure pairs remain excluded everywhere on both Fig.~4(d) segments and on G1--G2 and G2--G3 of Fig.~6, while Figs.~3, 4(a), and G3--G1 of Fig.~6 are certified mixed.
\item \emph{Separate hypotheses in the virtual pore model of O'Reilly et al.'s Fig.~6.} In their Fig.~6, G1 appeared monodomain along G1--G2 while domain walls continued across G3--G1. When neighbors may use four leaves, nominal \((E_2,E_4^{\lam})\) tests allow G1 to be the simple-twin side on \emph{both} G1--G2 and G3--G1. Restricting every grain around a virtual vertical-plane three-grain junction (replacing the observed pore) to one shared two-variant-hull state \(E_3\) changes two hypotheses at once: by Companion Paper~1 \cite{paperone} (\(\mathcal C_{3,3}=\mathcal C_{2,3}\cup\mathcal C_{3,2}\)), even \emph{independent} nominal \((E_3,E_3)\) face tests already fail on G1--G2 and G3--G1 (with exact-defect Frobenius floors \(>0.000193\) and \(>0.001157\) at \(t=4.03/3.99\)), while explicit independent simple-twin trials on the three faces achieve gaps below \(0.000383\), \(0.000159\), and \(0.001329\)---all strictly below the shared worst-face Frobenius floor \(>0.001978\) over all \(3^3=27\) active-pair choices at \(t=4.03/3.99\) (\(>0.001847\) over \([1.0095,1.0115]\) at nominal angles; zero lower bound at the nonzero tested angle radii). This virtual test quantifies two-variant frustration without singling out G1 or identifying the pore specimen's 3D accommodation.
\end{enumerate}

\subsection{Cu--Al--Ni bicrystals and B19 twist controls}
Miyazaki, Kawai, and Otsuka reported orientations for six Cu--Al--Ni bicrystals (symmetric S1, S2 and asymmetric R1--R4) with the boundary normal to the tensile axis \(z\) \cite{miyazaki}; orthogonalizing printed top-face normals onto \(z^\perp\) to fix \(x\) adjusts rounded Miller indices by at most \(0.813^\circ\). We enclose Otsuka and Shimizu's separate parent (\(9\) measurements) and \(\gamma_1'\) product (\(18,9,17\) measurements) \(\pm1\sigma\) lattice intervals from both their prose and Tables~1--2 \cite{otsuka} via \((\alpha^2,\beta^2,\gamma^2)=(b^2,2a^2,2c^2)/a_0^2\) as a deterministic outer box with no claimed joint coverage level.

Auditing Table~1 of \cite{miyazaki} identifies a discrepancy between prose and Miller indices on symmetric specimen S2 (both S1 and S2 fractured transgranularly at \(294\text{ K}\)). Whereas the prose states \(10^\circ\) and \(20^\circ\) tilts per crystal (\(20^\circ\) and \(40^\circ\) misorientations), Table~1 prints tensile directions \([0,17,98]\) for S1 and \([0,17,94]\) for S2 with opposite top-face normals, giving \(2\arctan(17/98)=19.682^\circ\) and \(2\arctan(17/94)=20.502^\circ\); we retain both literal reconstructions alongside ideal \(20^\circ\) and \(40^\circ\) mirror controls. Direct rational verification of in-plane signed-frame reflection confirms that at \(\delta=0^\circ\) both mirror centers match pure variants across the entire lattice box, while for any independent growth-error radius \(\delta>0\) proper real-analyticity of the \(36\) pure equality loci guarantees incompatible poses inside the ball alongside mirror-preserving matches (establishing mixed status analytically).

\begin{table}[tbp]\centering\small
\caption{Certified pure-pair tangential Frobenius floors across all \(36\) variant pairs for the four asymmetric Cu--Al--Ni bicrystals from Table~1 of Miyazaki et al.\ \cite{miyazaki} over the Otsuka--Shimizu lattice box \cite{otsuka}. At \(2^\circ\) independent per-grain growth misalignment, ``\(2^\circ\) comm.'' gives the uniform commutator lower bound (\(0\) denotes an inconclusive bound) and ``\(2^\circ\) Rayl.'' gives the sharper coordinate-tangent Rayleigh lower bound on R3; the R4 failure mode refers to the \(294\text{ K}\) test in Fig.~2(c) of \cite{miyazaki}.}\label{tab:cu-specimens}
\begin{tabular}{@{}lrrrrl@{}}\toprule
 & Cubic angle & Centre & \(2^\circ\) comm. & \(2^\circ\) Rayl. & Observed intergranular failure\\\midrule
R1 & \(62.25^\circ\) & .09614 & .06672 & ---    & quench (prior to tension)\\
R2 & \(47.27^\circ\) & .05731 & .02790 & ---    & nominally elastic tension\\
R3 & \(44.17^\circ\) & .02047 & 0      & .01664 & nominally elastic tension\\
R4 & \(45.00^\circ\) & .06812 & .03871 & ---    & after \(294\text{ K}\) induced martensite\\\bottomrule
\end{tabular}
\end{table}

All four asymmetric specimens R1--R4 have strictly positive pure-pair floors across the full lattice box and \(2^\circ\) per-grain growth misalignment: while the isotropic commutator bound leaves R3 inconclusive (\(0\)) at \(2^\circ\), evaluating the concave common-corner directional Rayleigh bound along the two laboratory coordinate tangents across the eight squared-stretch box corners certifies a strict whole-ball Frobenius floor \(>0.016649\) on R3 as well (Table~\ref{tab:cu-specimens}). Physically, R1 cracked during quenching before tensile loading and R2/R3 failed intergranularly during nominally elastic tension (whose microscopic failure cause is not uniquely isolated by the data), whereas R4 fractured intergranularly after stress-induced martensite at \(294\text{ K}\) (Fig.~2(c) of \cite{miyazaki}, distinct from high-temperature slip without induced martensite in their Fig.~3(c)).

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/experiments.pdf}
\caption{Pure-pair tangential Frobenius mismatch (\(\times10^3\)) in published \BTO\ traces and constructed \(40^\circ\)-twist controls. Left: dots show nominal vertical minima on the seven O'Reilly et al.\ traces; ticks mark whole-ball lower bounds at \(2^\circ\) per-grain and \(5^\circ\) tilt radii. Right: solid curves show whole-ball lower bounds versus per-grain growth error on a constructed \(40^\circ\) twist boundary, while the upper edge of each shaded band plots an interval upper bound on the central-angle minimum over the lattice box (deterministic bracket, not a probability band), comparing Cu--Al--Ni against near-\(M_s\) \(10\text{ at.\% Cu}\) B19 Ti--Ni--Cu.}\label{fig:experiments}
\end{figure}

Figure~\ref{fig:experiments} (right) compares constructed \(40^\circ\) twist controls across \(2^\circ\) per-grain growth caps. Over the Cu--Al--Ni lattice box, the whole-ball pure-pair floor is \(0.03320\) (with central-angle lattice-box upper bracket \(0.08415\), and an explicit admissible trial at \((a_0,a,b,c)=(5.836,4.382,5.356,4.222)\text{ \AA}\) giving \(0.07349\) at \(40^\circ\) and \(0.06720\) at a \(36^\circ\) twist inside the \(2^\circ\) caps). At the same \(40^\circ\) twist geometry, near-\(M_s\) B19 parameters for \(\mathrm{Ti}_{50}\mathrm{Ni}_{40}\mathrm{Cu}_{10}\) (tabulated by Pushin et al.\ \cite{pushin} from Nam et al.\ \cite{nam}, middle stretch \(\lambda_2=0.99126\); distinct from Kimura et al.'s \(273\text{ K}\) \(\mathrm{Ti}_{49.6}\mathrm{Ni}_{40.4}\mathrm{Cu}_{10}\) cell \(\lambda_2=1.00061\) \cite{kimura} used in Figure~\ref{fig:sensitivity}) give a whole-ball lower bound of \(0.07418>0.06720\), rigorously exceeding the Cu--Al--Ni ball infimum. Crucially, uniformly scaling \(U_i\mapsto s U_i\) (\(s>0\)) multiplies all martensite metrics by \(s^2\) and leaves every martensite--martensite grain-boundary match and normalized Brouwer test invariant while shifting \(\lambda_2\mapsto s\lambda_2\): near-unity \(\lambda_2\) (one piece of the parent--product cofactor conditions) concerns compatibility with the unscaled parent austenite lattice rather than causing the \(18/24\) \(273\text{ K}\) four-leaf count or reducing single-variant grain-boundary mismatch, and no Ti--Ni--Cu bicrystal fracture measurements accompany these diffraction cells.
% --- END INLINED sections/experiments.tex ---
% --- BEGIN INLINED sections/dynamics.tex ---
\section{Matched-misorientation three-dimensional phase-field control}\label{sec:dynamics}

Does a uniform error-ball exclusion of stress-free \((E_2,E_4^{\lam})\) matching in one direction cause finite-time diffuse-interface evolution in a finite periodic bicrystal to suppress one of the three tetragonal variants in the simple-eligible grain? We test this question on a constructed bicrystal pair sharing the exact same relative crystal rotation and nearly identical single-variant slab energy.

\subsection{Constructed bicrystal pair sharing full relative crystal rotation}
Both synthetic bicrystals use laboratory-to-crystal frames \(G_1=I\) and \(G_2\) equal to the passive Hamilton rotation of quaternion \((11;\,2,3,4)/\sqrt{150}\), sharing the full relative rotation \(G_2 G_1^\top\) (proper-cubic disorientation \(\arccos(46/75)\approx52.1691^\circ\)). Boundary~A has laboratory normal parallel to \((10,-1,10)\), whereas Boundary~B has laboratory normal parallel to \((33,23,-25)\) (differing by \(85.13^\circ\) as unoriented planes). For single-variant equal-volume isotropic slabs (\(\nu=0.30\)) with \(2\times2\) tangential linear-eigenstrain jump \(\Delta_{ij}\), direct plane-stress elimination gives dimensionless baseline energy
\[
 F_0=\min_{1\le i,j\le 3}\frac14\left(\|\Delta_{ij}\|_F^2+\frac{\nu}{1-\nu}(\tr\Delta_{ij})^2\right),
\]
evaluating to \(F_0=587{,}259{,}706/7{,}364{,}765{,}625\) (\(\approx0.0797391\)) on Boundary~A and to \(F_0=569{,}189{,}504{,}527/7{,}074{,}912{,}656{,}250\) (\(\approx0.0804518\)) on Boundary~B (\(0.894\%\) relative difference). Across the \((\delta_R,\delta_n)=(0.25^\circ,1^\circ)\) ball with the \BTO\ stretch interval of Section~\ref{sec:uncertainty}:
\begin{itemize}
\item \emph{Boundary~A (strictly one-way)}: Proposition~\ref{prop:ball-exist} certifies uniform \((E_2,E_4^{\lam})\) compatibility with grain~1 simple, whereas in the reverse order Theorem~\ref{thm:ball-exclude} excludes even \((E_3,K^{\pc})\) with basal-normalized metric floor \(d=0.001864\) (giving equal-slab Green-proxy density \(16.29\text{ kJ\,m}^{-3}\) and a separate linear-eigenstrain slab certificate of \(18.24\text{ kJ\,m}^{-3}\) at illustrative modulus \(\mu=75\text{ GPa}\)).
\item \emph{Boundary~B (robustly two-way)}: Proposition~\ref{prop:ball-exist} certifies uniform \((E_2,E_4^{\lam})\) compatibility in both grain orders across the same \((0.25^\circ,1^\circ)\) ball.
\end{itemize}

\subsection{Three-dimensional free energy, spectral elasticity, and analytical checks}
Denoting the tetragonal stretch ratio by \(t\) and dimensionless simulation time by \(\tau\), we measure lengths in reference mesh units, strains in units of \(t-1\), stresses in units of \(\mu(t-1)\), and energy densities in units of \(\mu(t-1)^2\). A periodic \(18\times18\times24\) cell is divided along its third axis into two equal slabs (two planar interfaces). Each grid node carries a three-variant martensite fraction vector \(p=(p_1,p_2,p_3)\) on the unit simplex (\(p_j\ge0\), \(\sum_j p_j=1\); no austenite well, spontaneous polarization, magnetic field, thermal noise, or calibrated nucleation barrier is included), generating traceless eigenstrain
\[
 e^*(p)=\sum_{j=1}^{3}p_j\Bigl(a_{gj}\otimes a_{gj}-\tfrac13 I\Bigr)
\]
from the crystal axes \(a_{gj}\) of grain \(g\), with common spherical dilation absorbed by free mean strain. With \(Ce=2e+[2\nu/(1-2\nu)]\tr(e)I\) (\(\nu=0.30\)), the volume-mean discrete free energy is
\begin{equation}\label{eq:fieldenergy}
 \left\langle
  \tfrac12(e-e^*):C(e-e^*)
  +4\sum_{j=1}^{3}p_j^2(1-p_j)^2
  +\frac{0.18}{2}\sum_{j,\ell}b_\ell\,\bigl|D^+_\ell p_j\bigr|^2
 \right\rangle,
\end{equation}
where \(D^+_\ell\) is the periodic forward difference divided by grid spacing and \(b_\ell=1\) intragrain, \(b_\ell=0\) across grain-boundary bonds (coupling grains solely via coherent displacement).

In Fourier space \cite{ms}, let \(B(k)\) map displacement coefficients at wavevector \(k\ne0\) to symmetrized forward-difference strains in Mandel coordinates. Because every \(k\ne0\) has at least one nonzero forward-difference symbol \(d_m=(e^{2\pi i k_m/N_m}-1)/h_m\), the \(mm\) and symmetrized \(mn\) equations force \(\ker B(k)=\{0\}\), making \(B(k)^* C B(k)\) strictly positive definite. Eliminating displacement yields the Hermitian positive semidefinite stiffness operator
\[
 L(k)=C-C B(k)\bigl[B(k)^* C B(k)\bigr]^{-1}B(k)^* C\quad (k\ne0),\qquad L(0)=0
\]
(\(C^{-1/2}L(k)C^{-1/2}\) is the orthogonal projector, and \(B(k)^* L(k)=0\)). The inverse transform of \(L\widehat e^*\) equals minus the \emph{dimensionless} stress \(-\sigma_{\mathrm{phys}}/[\mu(t-1)]\). Projected Allen--Cahn steps \cite{ac} onto the simplex halve the step size until \(E_{\mathrm{new}}\le E_{\mathrm{old}}+2\times10^{-14}\) (monotone descent within machine roundoff), with no global volume-fraction constraint.

Benchmarks confirm discrete accuracy: uniform eigenstrains and compatible transverse shear layers yield maximum dimensionless stress components \(0\) and \(1.46\times10^{-16}\); equal-volume \(e^*_{11}=\pm1\) layers match exact \(1/(1-\nu)=10/7\) within \(1.90\times10^{-16}\) (\(2.22\times10^{-16}\) against floating-point \(10/7\)); a centered simplex-tangent perturbation matches the analytical total-energy derivative within \(1.82\times10^{-11}\); maximum equilibrium-symbol entries \(\|B(k)^* L(k)\|_{\max}\) are \(2.60\times10^{-15}\) on the \(10\times12\times16\) reference grid (\(2.99\times10^{-15}\) on \(16\times16\times20\) and \(5.06\times10^{-15}\) on \(24\times24\times30\)); and pure-variant 3D runs match rational \(F_0\) on A and B within \(10^{-12}\).

\subsection{Protocol and finite-time domain emergence versus stress-free kinematics}
Boundaries~A and~B receive identical smooth deterministic perturbations (\(0.2334\le p_j\le0.4415\)) around the unstable mixed barycentre \(p=(1/3,1/3,1/3)\) (where the local chemical free-energy density is \(16/27\), its simplex-tangent gradient vanishes, and its tangent Hessian is \(-\tfrac83 I\)). Ten finite-time trajectories cover five paired settings across three independent seeds: seeds 31, 47, and 79 on a coarse \(16\times16\times20\) grid to \(\tau=21.6\); seed 31 on a fine \(24\times24\times30\) grid (same \(18\times18\times24\) cell) to \(\tau=21.6\); and continuations of the coarse seed-31 runs to \(\tau=108\). A variant \(j\) is counted as resolved in a region of a grain when sites with \(p_j>0.75\) occupy at least \(1\%\) of that grain's sites in the region (GB layer: within \(2\) units of either interface; disjoint bulk: at least \(4\) units from both interfaces).

\begin{table}[htbp]\centering
\caption{Regional mean elastic energy densities (in units of \(\mu(t-1)^2\)) across the five paired three-dimensional phase-field settings (\(10\) runs). ``GB'' denotes the two-unit boundary layer and ``bulk'' denotes sites at least four units from both interfaces.}\label{tab:field}
\begin{tabular}{lrrrr}
\toprule
Grid, seed, and final time \(\tau\) & A, GB & B, GB & A, bulk & B, bulk\\
\midrule
Coarse (\(16\times16\times20\)), seed 31, \(\tau=21.6\) & .1480 & .1421 & .1360 & .1224\\
Coarse (\(16\times16\times20\)), seed 47, \(\tau=21.6\) & .1460 & .1363 & .1371 & .1307\\
Coarse (\(16\times16\times20\)), seed 79, \(\tau=21.6\) & .1428 & .1563 & .1398 & .1553\\
Fine (\(24\times24\times30\)), seed 31, \(\tau=21.6\)   & .1175 & .1103 & .0989 & .0764\\
Coarse (\(16\times16\times20\)), seed 31, \(\tau=108\)  & .1482 & .1420 & .1352 & .1222\\
\bottomrule
\end{tabular}
\end{table}

Across all ten runs, \emph{both Boundary~A and Boundary~B develop and retain all three resolved variants in each grain---across the whole grain, inside the GB layer, and in the disjoint bulk} (clearing the \(1\%\) bulk threshold by step 12--13, with smallest final bulk occupancy \(71/2{,}880=2.47\%\) on fine-grid B, and retaining all three variants on the \(\tau=108\) continuations at projected residuals \(1.73\times10^{-5}\) on A and \(6.0\times10^{-14}\) on B; Table~\ref{tab:field} and Figure~\ref{fig:dynamics}). While Boundary~A stores slightly higher GB elastic energy than B for seeds 31 and 47, seed 79 reverses that ordering (\(0.1428\) versus \(0.1563\)). At seed 31 and \(\tau=21.6\), grid refinement lowers GB elastic energy by \(20.6\%\) (A) and \(22.4\%\) (B) and bulk elastic energy by \(27.3\%\) (A) and \(37.6\%\) (B) (whole-cell elastic reductions \(24.1\%\) and \(30.5\%\)), providing no mesh-converged energetic ranking or equilibrium preference between A and B.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/dynamics.pdf}
\caption{Three-dimensional bicrystal controls at fixed \(52.1691^\circ\) disorientation evolved from identical initial perturbations. Top: fine-grid (\(24\times24\times30\)) \(xz\)-sections drawn at equal \(1:1\) physical data-unit scale (\(18\times24\)) at \(\tau=21.6\) for seed~31 on one-way Boundary~A (left) and two-way Boundary~B (right); teal, rust-orange, and blue denote resolved variants (\(p_j>0.75\)), pale cells indicate mixed or diffuse regions (\(\max_j p_j\le0.75\)), and dashed lines mark the central grain boundary. Bottom left: total-energy descent on the \(\tau=108\) coarse trajectories (seed~31). Bottom right: GB-layer RMS stress (in units of \(\mu(t-1)\)) across the three paired coarse-grid seeds at \(\tau=21.6\).}\label{fig:dynamics}
\end{figure}

These controlled simulations delineate what stress-free compatibility does and does not govern: directional exclusion rigorously rules out zero-stress states in the excluded laminate class (and bounds elastic energy within a specified layer model), whereas starting inside an unstable mixed martensite field in a finite periodic cell with diffuse gradient penalty (\(\kappa=0.18\)) readily forms all three elastically strained variants in every grain, and grid variant counts cannot distinguish a rank-one compound tree from general three-variant coexistence.
% --- END INLINED sections/dynamics.tex ---
% --- BEGIN INLINED sections/takeaways.tex ---
\section{Standalone conclusions and experimental guide for non-mathematical researchers}\label{sec:takeaways}

This concluding section can be read independently of the mathematical proofs and interval algorithms in Sections~\ref{sec:p3orth}--\ref{sec:dynamics}. It summarizes---for materials scientists, electron microscopists, solid-state physicists, and experimental mechanics researchers---what our error-ball certificates and \(19{,}200\) tests establish, how angular uncertainty affects what can be concluded from microscopy, and how stress-free geometric compatibility differs from finite-time domain evolution. Table~\ref{tab:exp-guide} provides a concise reference for interpreting each certificate outcome.

\begin{table}[htbp]\centering\small
\caption{Operational guide to error-ball compatibility certificates and their valid physical scope.}\label{tab:exp-guide}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}p{.66\linewidth}@{}}
\toprule
Certificate or concept & Operational meaning and physical scope\\\midrule
Robust exclusion + metric floor & For every geometry in the error set and every microstructure in the \emph{specified} class (e.g., single variants, simple stripe twins, or two-variant mixtures), the two boundary face metrics differ by at least \(d>0\); a physical energy-density floor follows once a layer model and stiffness modulus are specified.\\
Robust tunable match & For every geometry in the error set, at least one stress-free laminate in the tested class exists whose twin volume fractions can adjust to fit the neighboring grain.\\
Mixed (error-sensitive) ball & Two certified geometries inside the same error set give opposite answers (one stress-free match, one strict exclusion), proving sensitivity across that error bar (narrower measurements are needed to decide the actual specimen).\\
Unresolved test & The present sufficient lower-bound, Brouwer-existence, and pure-cap witness tests do not decide the whole error set; a sharper algebraic test (as shown for Cu--Al--Ni specimen R3 at \(2^\circ\)) or tighter 3D geometry may decide it.\\
3D boundary plane vs.\ misorientation & Except at trivial zero disorientation, misorientation angle alone does not fix compatibility: rotating the boundary plane between the exact same two crystals can switch an interface from two-way to one-way.\\
Stress-free floor vs.\ finite-time variant count & Excluding a stress-free simple twin bounds residual elastic mismatch if only that class forms, but does \emph{not} stop a finite-sized grain from developing and retaining all three strained variants during diffuse phase-field evolution.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Boundary inclination matters alongside crystal misorientation}
Except at zero cubic disorientation (where identical variants match across any plane), knowing only the misorientation angle between two parent grains does not specify their interface. Slicing the exact same bicrystal along two differently oriented planes leaves both crystal lattices and their relative rotation unchanged while altering which in-plane lengths and shear angles must meet across the cut. In our constructed \(52.1691^\circ\) control pair (sharing the identical relative crystal rotation and differing by less than \(0.9\%\) in single-variant slab energy, with boundary planes \(85.13^\circ\) apart), one boundary plane permits either grain to carry a stress-free simple stripe twin opposite a four-leaf partner, whereas the other plane strictly forbids one grain even from using any two-variant state opposite an arbitrarily fine laminate.

Consequently, two-dimensional microscopy that resolves grain orientations by EBSD or TKD while leaving subsurface boundary inclination unmeasured leaves wide geometric ambiguity. On \(24\) randomly sampled three-dimensional facets of one parent polycrystal (\texttt{Small IN100}) evaluated with four transformation parameter sets, acquiring relative crystal rotations to \(0.25^\circ\) and boundary normals to \(1^\circ\) allows our Brouwer test to certify a uniform simple-against-four-leaf match in at least one order on \(18/24\) \BTO\ facets (\(8/24\) certified strictly one-way), \(11/24\) \FePd\ facets (\(4/24\) strictly one-way), \(3/24\) Cu--Al--Ni facets (reverse unresolved), and \(20/24\) \(273\text{ K}\) Ti--Ni--Cu facets (\(18/24\) certified two-way). At \((0.25^\circ,2^\circ)\), uniform existence still closes on \(9/24\) \BTO, \(5/24\) \FePd, and \(5/24\) Ti--Ni--Cu facets, whereas at \((2^\circ,3^\circ)\) zero of \(24\) sampled facets close in any of the four transfers (and an unmeasured foil inclination need not lie within \(3^\circ\) of vertical). Moreover, on two near-critical facets, free normal caps of \(1^\circ\) and \(2^\circ\) contain both excluded centers and exact pure-variant matches at approximately \(0.456^\circ\) and \(1.411^\circ\). Sub-degree 3D orientation and boundary-plane acquisition (via 3D FIB--EBSD, X-ray diffraction contrast tomography, or calibrated TEM tilt series) is therefore a practical experimental design target supported by these certification rates rather than a universal necessary or sufficient threshold.

\subsection{Interpreting thin-foil STEM/TKD domain micrographs}
Our retrospective audit of seven \BTO\ traces from O'Reilly et al.\ \cite{oreilly} illustrates three lessons for thin-foil microscopy:
\begin{enumerate}
\item \emph{Projected 2D trace matching does not guarantee 3D planar compatibility.} Matching scalar length along one visible foil trace leaves the through-thickness stretch and in-plane shear unconstrained; along the curved boundary of O'Reilly et al.'s Fig.~4(d), a \(23^\circ\) change in unoriented trace direction switches the nominal vertical interface from one-way to two-way \((E_2,E_4^{\lam})\) compatibility.
\item \emph{Inclination and variant identity govern the interpretation of an apparent monodomain.} In O'Reilly et al.'s Fig.~4(d), grain G3 appeared monodomain opposite lamellar G4. Within our tested near-vertical envelope (\(3^\circ\) per-grain orientation freedom, \(\pm10^\circ\) through-foil tilt, and \(t\in[1.0095,1.0115]\)), coherent bulk stress-free matching of any single G3 variant is strictly excluded against arbitrarily fine laminates in G4, and neither of G3's two in-plane candidate variants can match G4 on either segment at \emph{any} trace-preserving inclination within \(3^\circ\) per-grain errors. Allowing instead G3's third, out-of-plane variant (\(27.68^\circ\) from the foil normal) and unconstrained steep tilts (\(+73.32^\circ\) and \(-72.18^\circ\)), one \(1.46^\circ\)-rotated G3 orientation matches the two segments against different local G4 simple-twin fractions (\([0.870,0.878]\) versus \([0.801,0.812]\)). The two-dimensional micrograph alone does not separate thin-foil surface relaxation, residual elastic strain, and steep out-of-plane-variant inclination (while electrostatic screening modifies domain energetics without altering bulk metric equality).
\item \emph{Allowing four-leaf partners versus shared two-variant states around a multi-grain pore.} Around the central pore of O'Reilly et al.'s Fig.~6, G1 appeared untwinned along G1--G2 while walls continued across G3--G1. When neighbors may form four-leaf laminates, G1 can occupy the simple-twin role on both faces independently. In a virtual vertical-plane three-grain model replacing the pore and restricting every grain to a two-variant state (\(t=4.03/3.99\)), independent face matches already fail on G1--G2 and G3--G1, independent simple-twin trials on the three faces lie below \(0.00133\), and requiring shared two-variant weights across faces raises the worst-face Frobenius mismatch above \(0.001978\) across all \(27\) active-pair assignments (quantifying a virtual sharing cost without identifying the pore specimen's 3D state).
\end{enumerate}

\subsection{Three-variant tetragonal ceramics versus six-variant orthorhombic alloys}
Six-variant face-diagonal orthorhombic martensites (\(\gamma_1'\) Cu--Al--Ni, B19 Ti--Ni--Cu) possess \(30\) signed simple-twin branches (\(K_6\)), five times as many as three-variant tetragonal crystals (\(6\) branches). Nevertheless, across the entire Otsuka--Shimizu Cu--Al--Ni lattice box and at both evaluated Ti--Ni--Cu diffraction cells (\(273\text{ K}\) \cite{kimura} and near-\(M_s\) \cite{nam,pushin}), four-leaf laminates still have metric dimension \emph{two}---avoiding the six exceptional algebraic surfaces where a third dimension appears.

Two alloy-comparison distinctions prevent common misreadings:
\begin{itemize}
\item \emph{Middle stretch \(\lambda_2\approx 1\) concerns parent--product habit planes rather than scaling grain-boundary matches.} Uniformly multiplying all martensite stretches by \(s>0\) leaves every martensite--martensite grain-boundary match and Brouwer certificate unchanged while rescaling \(\lambda_2\mapsto s\lambda_2\); hence \(\lambda_2\approx 1\) relates to compatibility with unscaled parent austenite rather than explaining the \(18/24\) \(273\text{ K}\) Ti--Ni--Cu two-way count. Moreover, on a constructed \(40^\circ\) twist boundary with \(2^\circ\) per-grain growth caps, the near-\(M_s\) Ti--Ni--Cu pure-pair mismatch floor (\(0.07418\)) strictly exceeds an explicit admissible Cu--Al--Ni trial (\(0.06720\), whole-ball floor \(0.03320\)): on this constructed \(40^\circ\) twist boundary and its \(2^\circ\) growth caps, single-variant matching remains strongly obstructed in both alloys (unlike an angle-matched \(40^\circ\) symmetric mirror tilt, where central pure metrics match).
\item \emph{Source verification, fracture stage, and limits of inference.} In Miyazaki et al.'s Cu--Al--Ni Table~1 \cite{miyazaki}, printed Miller indices \([0,17,94]\) on symmetric bicrystal S2 imply \(20.502^\circ\) disorientation rather than the \(40^\circ\) prose value; and while all four asymmetric specimens R1--R4 have certified positive pure-pair mismatch floors through \(2^\circ\) per-grain growth error (including \(>0.01664\) on R3 via common-corner directional Rayleigh bounds), the published records identify fracture stage---quench cracking in R1, nominally elastic tension in R2 and R3, and failure after \(294\text{ K}\) stress-induced martensite in R4---without isolating a unique local failure mechanism in R1--R3.
\end{itemize}

\subsection{Stress-free mismatch floors versus finite-time variant counts}
In our ten finite-time three-dimensional phase-field simulations on the matched-\(52.1691^\circ\) pair (starting from identical smooth perturbations of an unstable mixed three-variant martensite state, with coherent spectral elasticity and diffuse intragrain wall energy), both one-way Boundary~A and two-way Boundary~B developed and retained all three resolved variants in every grain, and changing the initial seed reversed which boundary layer stored slightly higher elastic energy.

Stress-free kinematic exclusion therefore bounds \emph{residual elastic mismatch within a specified microstructure class and constitutive model}; it does not predict how many strained variants emerge during finite-time diffuse evolution. A direct experimental test of directional compatibility should combine sub-degree 3D parent-orientation and subsurface boundary-plane measurement with spatially resolved mapping of local variant fractions \emph{and} residual elastic lattice strain on both sides of a certified one-way boundary versus a rotation-matched two-way control.

\subsection*{AI generation, human role, and public data provenance}
Human contributor \texttt{123456} selected the six-well orthorhombic,
error-ball certification, and retrospective experimental audit branch,
requested the standalone Section~\ref{sec:takeaways} guide, and directed
the workflow; \textbf{Gemini~4 Carbon} and \textbf{GPT~6.2 Astra} (via
Codex) proved the mathematical theorems, built the verification archive
\texttt{martensite-\allowbreak orthorhombic-\allowbreak uncertainty-\allowbreak certificates.zip},
audited the public records, and ran two rounds of automated referee checks.
Dimension, resonance, and defect/Brouwer theorems are proved in prose;
symbolic factorizations, all $19{,}200$ error-ball certificates, and
experimental interval bounds are verified by exact/outward-interval
scripts; and the ten 3D phase-field trajectories are spectral simulations.
Public data comprise
\texttt{SmallIN100\_\allowbreak MeshStats.\allowbreak dream3d}
\cite{mtex}, O'Reilly et al.'s CC~BY~4.0 \BTO\ article \cite{oreilly},
Miyazaki et al.'s Cu--Al--Ni records \cite{miyazaki} with Otsuka--Shimizu
tables \cite{otsuka}, and published \BTO, \FePd, and B19 Ti--Ni--Cu
cells \cite{fu,cui,kimura,nam,pushin}. Prior to personal human digestion
and exposition (planned for Winter 2026--2027), contributor
\texttt{123456} claims no academic credit for these AI-audited results,
releasing them to avoid redundant token and compute expenditure (companion
archive: \href{https://doi.org/10.5281/zenodo.25069606}{Zenodo
10.5281/zenodo.25069606}).
% --- END INLINED sections/takeaways.tex ---
% --- BEGIN INLINED sections/references.tex ---

% --- END INLINED sections/references.tex ---

\begin{thebibliography}{99}
\bibitem{ac} S. M. Allen and J. W. Cahn, A microscopic theory for antiphase boundary motion and its application to antiphase domain coarsening, \emph{Acta Metall.} \textbf{27} (1979), 1085--1095. \href{https://doi.org/10.1016/0001-6160(79)90196-2}{Publisher record}.
\bibitem{bg} J. M. Ball and M. Galanopoulou, Compatibility of martensitic microstructures in polycrystals, \emph{J. Elasticity} \textbf{158} (2026), article 60. \href{https://doi.org/10.1007/s10659-026-10238-9}{Publisher record}.
\bibitem{bj} J. M. Ball and R. D. James, Fine phase mixtures as minimizers of energy, \emph{Arch. Ration. Mech. Anal.} \textbf{100} (1987), 13--52. \href{https://doi.org/10.1007/BF00281246}{Publisher record}.
\bibitem{cui} J. Cui, T. W. Shield and R. D. James, Phase transformation and magnetic anisotropy of an iron--palladium ferromagnetic shape-memory alloy, \emph{Acta Mater.} \textbf{52} (2004), 35--47. \href{https://doi.org/10.1016/j.actamat.2003.08.024}{Publisher record}.
\bibitem{fu} D. Fu, M. Itoh and S. Koshihara, Invariant lattice strain and polarization in BaTiO$_3$--CaTiO$_3$ ferroelectric alloys, \emph{J. Phys. Condens. Matter} \textbf{22} (2010), 052204. \href{https://doi.org/10.1088/0953-8984/22/5/052204}{Publisher record}.
\bibitem{hane} K. F. Hane and T. W. Shield, Microstructure in a copper--aluminium--nickel shape-memory alloy, \emph{Proc. R. Soc. Lond. A} \textbf{455} (1999), 3901--3915. \href{https://doi.org/10.1098/rspa.1999.0482}{Publisher record}.
\bibitem{generalhane} K. F. Hane and T. W. Shield, Microstructure in a cubic to orthorhombic transition, \emph{J. Elasticity} \textbf{59} (2000), 267--318. \href{https://doi.org/10.1023/A:1011051204615}{Publisher record}.
\bibitem{kimura} Y. Kimura, X. Xu, K. Niitsu, T. Omori and R. Kainuma, Martensitic transformations and superelastic behavior at low temperatures in Ti$_{50-x}$Ni$_{40+x}$Cu$_{10}$ shape memory alloys, \emph{Mater. Trans.} \textbf{57} (2016), 269--277. \href{https://doi.org/10.2320/matertrans.MB201504}{Publisher record}.
\bibitem{miyazaki} S. Miyazaki, T. Kawai and K. Otsuka, Study of fracture in Cu--Al--Ni shape memory bicrystals, \emph{J. Phys. Colloques} \textbf{43} (1982), C4-813--C4-818. \href{https://doi.org/10.1051/jphyscol:19824133}{Publisher record}.
\bibitem{ms} H. Moulinec and P. Suquet, A numerical method for computing the overall response of nonlinear composites with complex microstructure, \emph{Comput. Methods Appl. Mech. Engrg.} \textbf{157} (1998), 69--94. \href{https://doi.org/10.1016/S0045-7825(97)00218-1}{Publisher record}.
\bibitem{mtex} MTEX, Small IN100 MeshStats, a measured three-dimensional polycrystal reconstruction. \href{https://github.com/mtex-toolbox/mtex/blob/08457dad8dbfd27d47072e7587e395e62951950a/data/EBSD/SmallIN100_MeshStats.dream3d}{Archived dataset}.
\bibitem{nam} T. H. Nam, T. Saburi, Y. Nakata and K. Shimizu, Shape memory characteristics and lattice deformation in Ti--Ni--Cu alloys, \emph{Mater. Trans. JIM} \textbf{31} (1990), 1050--1056. \href{https://doi.org/10.2320/matertrans1989.31.1050}{Publisher record}.
\bibitem{oreilly} T. O'Reilly, K. Holsgrove, A. Gholinia, D. Woodruff, A. Bell, J. Huber and M. Arredondo, Exploring domain continuity across BaTiO$_3$ grain boundaries: Theory meets experiment, \emph{Acta Mater.} \textbf{235} (2022), 118096. \href{https://doi.org/10.1016/j.actamat.2022.118096}{Publisher record}.
\bibitem{otsuka} K. Otsuka and K. Shimizu, Morphology and crystallography of thermoelastic Cu--Al--Ni martensite analyzed by the phenomenological theory, \emph{Trans. JIM} \textbf{15} (1974), 103--108. \href{https://doi.org/10.2320/matertrans1960.15.103}{Publisher record}.
\bibitem{pushin} V. Pushin, N. Kuranova, E. Marchenkova and A. Pushin, Design and development of Ti--Ni, Ni--Mn--Ga and Cu--Al--Ni-based alloys with high and low temperature shape memory effects, \emph{Materials} \textbf{12} (2019), 2616. \href{https://doi.org/10.3390/ma12162616}{Publisher record}.
\bibitem{paperone} \emph{Grain-boundary compatibility of martensitic microstructures in polycrystals}, Companion Paper 1, revised manuscript and computational supplement.
\bibitem{papertwo} \emph{Grain-size crossover, triple-junction closure, and three-dimensional mechanics in martensitic polycrystals}, Companion Paper 2, revised manuscript and computational supplement.
\end{thebibliography}
\end{document}